\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage{enumitem}
\usepackage[hidelinks,breaklinks=true,hypertexnames=false]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\usepackage{accsupp}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{equivasymptotic}{224D}
  \pdfglyphtounicode{similarequal}{2243}
  \pdfglyphtounicode{lscript}{2113}
  \pdfglyphtounicode{Rfractur}{211C}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{circleplustext}{2A01}
  \pdfglyphtounicode{greatermuch}{226B}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketleftBigg}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{bracketrightBigg}{005D}
  \pdfglyphtounicode{floorleftbig}{230A}
  \pdfglyphtounicode{floorleftBig}{230A}
  \pdfglyphtounicode{floorleftbigg}{230A}
  \pdfglyphtounicode{floorleftBigg}{230A}
  \pdfglyphtounicode{floorrightbig}{230B}
  \pdfglyphtounicode{floorrightBig}{230B}
  \pdfglyphtounicode{floorrightbigg}{230B}
  \pdfglyphtounicode{floorrightBigg}{230B}
  \pdfglyphtounicode{ceilingleftbig}{2308}
  \pdfglyphtounicode{ceilingleftBig}{2308}
  \pdfglyphtounicode{ceilingleftbigg}{2308}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingrightbig}{2309}
  \pdfglyphtounicode{ceilingrightBig}{2309}
  \pdfglyphtounicode{ceilingrightbigg}{2309}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{radicalbigg}{221A}
  \pdfglyphtounicode{radicalBigg}{221A}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{braceleftBig}{007B}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracerightBig}{007D}
  \pdfglyphtounicode{bracerightbigg}{007D}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{logicalandtext}{22C0}
  \pdfglyphtounicode{logicalanddisplay}{22C0}
\fi
\newcommand{\copyeq}[2]{\BeginAccSupp{method=escape,ActualText={\detokenize{#1}}}#2\EndAccSupp{}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\cO}{\mathcal O}

\newcommand{\cF}{\mathcal F}
\newcommand{\cM}{\mathcal M}
\newcommand{\ddc}{dd^c}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\bF}{b_{\mathrm F}}
\newcommand{\bH}{b_{\mathrm H}}
\newcommand{\sG}{\tau_{\mathrm G}}
\newcommand{\sA}{\tau_{\mathrm A}}
\newcommand{\sm}{\smallsetminus}

\newcommand{\eps}{\varepsilon}
\newcommand{\lra}{\longrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Sym}{Sym}

\setlist{itemsep=2pt,topsep=4pt}
\title{Stable Ample Bundles without Griffiths-Semipositive\\
Metrics in Prescribed Rank}
\author{Akihiro Koide\\[2pt]\small
\href{https://orcid.org/0009-0002-8391-3480}{ORCID: 0009-0002-8391-3480}}
\date{}
\hypersetup{pdftitle={Stable Ample Bundles without Griffiths-Semipositive Metrics in Prescribed Rank},pdfauthor={Akihiro Koide}}
\begin{document}
\maketitle

\begin{abstract}
On every smooth connected complex projective variety of dimension
\(n\ge2\), with any polarization, we construct slope-stable ample
bundles in each rank \(r\ge n\) admitting no smooth strongly
pseudoconvex complex Finsler metric with semipositive Kobayashi
curvature. In particular these bundles admit no Griffiths-semipositive
Hermitian metric. We determine the boundary of ampleness for the
constructed families. Even one integral twist inside this boundary,
the least curvature correction grows linearly with the normalized
slope, with constants depending only on dimension and rank.
The proof uses a threshold for plurisubharmonic seminorms on the
dual bundle that is invariant under finite pullback. For a stable nef
bundle on the plane we prove that this threshold exceeds \(1/16\).
Symmetric products and quotients with prescribed restrictions
transfer the obstruction to higher dimensions. In dimension three,
four cubics without a common zero give a nef rank-three bundle
of first degree seven. We also characterize the reduced curve
correspondences for which the gluing construction admits a
Griffiths-semipositive metric.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Ampleness can be tested on a projective bundle, whereas a
Griffiths-positive metric must control every direction in each
original vector space. The question raised by Griffiths
\cite[Problem~(0.9)]{Griffiths}, in its modern formulation using
ampleness in the sense of Hartshorne \cite{Hartshorne}, asks whether
ampleness suffices for such a metric. Counterexamples are known on
particular surfaces. We ask how much freedom one has in the choice of
the variety, the polarization and the rank, and how large a curvature
defect can be forced even for stable bundles.

Let \(X\) be smooth, connected and projective over \(\C\), and let
\(A\) be an ample line bundle. We use slope
\(\mu_A(E)=c_1(E)c_1(A)^{n-1}/\rk E\), where \(n=\dim X\).
We use lines for projectivization. Ampleness of \(E\) means ampleness of
\(\cO_{\PP(E^\vee)}(1)\).
Fix a positive curvature form \(\omega\) of \(A\).
For a bundle \(E\) write
\begin{equation}\label{eq:cost}
 \copyeq{b_F(E,omega) = inf of s >= 0 with K_G >= -s omega for some G}{
 \bF(E,\omega)=\inf\{s\ge0: K_G\ge-s\omega\ \text{for some }G\}.}
\end{equation}
Here \(G\) is the squared norm of a smooth strongly pseudoconvex
complex Finsler metric and \(K_G\) is its Kobayashi curvature,
normalized in Section~\ref{sec:threshold}. Restriction to Hermitian
metrics defines \(\bH(E,\omega)\), with curvature tested in the
Griffiths sense. We use \(A^n\) in intersection numbers for the top
self-intersection.

For a bundle \(B\) with ample determinant, write \(\sA(B)\) for
the infimum of rational \(t\) such that \(B\otimes(\det B)^t\)
is ample as a rational twist. We also use Demailly's Griffiths
threshold \(\sG(B)\), defined in Section~\ref{sec:conclusion}.
The first measures a boundary of ampleness, the second a boundary
of strict curvature positivity.

\begin{theorem}\label{thm:main}
Fix \(n\ge2\) and \(r\ge n\). There are positive integers \(c,h\)
and a number
\mbox{\(\copyeq{1/16 < lambda <= h}{1/16<\lambda\le h}\)}
depending only on \(n,r\) with the following property.
Let \(X\) be as above, of dimension \(n\), and take \(a\ge1\)
such that \(A^a\) is very ample. For each integer \(d\ge1\)
there exists an \(A\)-stable nef bundle \(B_{d,0}\) of rank \(r\)
which is not ample. For integers \(j\ge0\) set
\(\copyeq{B_(d,j) = B_(d,0) tensor A^j}{B_{d,j}=B_{d,0}\otimes A^j}\).
Then
\begin{equation}\label{eq:ampleboundary}
 \copyeq{det(B_(d,j)) is isomorphic to A^(acd+rj), tau_A(B_(d,j)) = -j/(acd+rj)}{
 \det B_{d,j}\simeq A^{acd+rj},\qquad
 \sA(B_{d,j})=-\frac{j}{acd+rj}.}
\end{equation}
For every positive curvature form \(\omega\) of \(A\),
\begin{equation}\label{eq:family}
 \copyeq{ad lambda - j <= b_F(B_(d,j),omega) <= b_H(B_(d,j),omega) <= max(ad h - j,0)}{
 ad\lambda-j\ \le\ \bF(B_{d,j},\omega)\
 \le\ \bH(B_{d,j},\omega)\ \le\ \max\{ad h-j,0\}.}
\end{equation}
One may take \((c,h)=(4,1)\) for \(n=r=2\) and
\((c,h)=(7,1)\) for \(n=r=3\).
\end{theorem}

Thus for every \(1\le j\le ad/16\) the bundle is stable and
ample, yet every smooth strongly pseudoconvex Finsler metric has
a negative curvature direction. This does not require curvature to
be negative in all directions at any point. The case \(j=1\)
lies just one integral twist inside the ample range.

\begin{corollary}\label{cor:linear}
Set \(\copyeq{B_d = B_(32d,ad)}{B_d=B_{32d,ad}}\).
The determinant is \(A^{kd}\) with
\(\copyeq{k = a(32c+r)}{k=a(32c+r)}\). With
\(\copyeq{u_d = mu_A(B_d)/A^n}{u_d=\mu_A(B_d)/A^n}\), one has
\begin{equation}\label{eq:main}
 \copyeq{alpha_(n,r) u_d <= b_F(B_d,omega) <= b_H(B_d,omega) <= beta_(n,r) u_d}{
 \alpha_{n,r}u_d\ \le\ \bF(B_d,\omega)\
 \le\ \bH(B_d,\omega)\ \le\ \beta_{n,r}u_d,}
\end{equation}
where
\begin{equation}\label{eq:constants}
 \copyeq{alpha_(n,r) = r/(32c+r), beta_(n,r) = (32h-1)r/(32c+r)}{
 \alpha_{n,r}=\frac{r}{32c+r},\qquad
 \beta_{n,r}=\frac{(32h-1)r}{32c+r}.}
\end{equation}
For the same families,
\begin{equation}\label{eq:demmain}
 \copyeq{tau_A(B_d) < 0 < alpha_(n,r)/r <= tau_G(B_d) <= beta_(n,r)/r}{
 \sA(B_d)<0<\alpha_{n,r}/r\le\sG(B_d)\le\beta_{n,r}/r.}
\end{equation}
\end{corollary}

Indeed \(u_d=ad(32c+r)/r\) and \(32\lambda-1>1\).
The determinant comparison in Proposition~\ref{prop:dem} gives
\eqref{eq:demmain}. For \(B_{d,1}\) with \(ad\ge32\), the corresponding
bounds in units of its own normalized slope hold with the same
lower constant and upper constant \(rh/c\), since
\(ad\lambda-1\ge ad/32\) and \(acd+r\le ad(c+r/32)\).

\subsection{Earlier results and the scope of the theorem}

For curves, Umemura \cite[Theorem~2.6]{Umemura} proves the equivalence
of ampleness and positivity. For line bundles the existence of a
positive metric follows from a projective embedding by a power.
Consequently the surface and rank-two case is minimal in both
parameters. We make no assertion about the whole range
\(2\le r<n\). The Finsler question here is on \(E\) itself.
The characterization of ampleness by negative Finsler geometry on
\(E^\vee\) in Kobayashi \cite[Theorem~5.1]{Kobayashi} concerns the
opposite sign on the dual.

Du and Xie \cite[Theorem~1.1]{DuXie} construct an ample rank-two
bundle on an abelian surface with no Griffiths-semipositive Hermitian
metric. OpenAI \cite[Theorem~1.1]{Quadric} constructs ample rank-two
bundles without Griffiths-positive Hermitian metrics on
\(\PP^1\times\PP^1\). Liu and Wan \cite[Theorem~1.1]{LiuWan} obtain
stable ample rank-two examples on every Hirzebruch surface, excluding
even semipositive Kobayashi curvature for smooth strongly pseudoconvex
Finsler metrics. Their Theorem~1.2 also gives the corresponding failure of
\(2\)-convexity for a complement with ample normal bundle and a
Stein hypersurface detecting the curvature obstruction.
Our results allow an arbitrary smooth projective base of the stated
dimension, an arbitrary polarization and a prescribed rank in the
indicated range.

Two ingredients from this literature are particularly relevant.
The construction by three graphs in \cite[Section~2]{Quadric} pairs
two quotients along a divisor and uses incompatible global dynamics
of their lifts. We use four graphs, including the diagonal, with a
symmetric gluing that descends through the ramified double cover of
the plane. We work with general seminorms, derive an explicit
curvature loss by a single contraction on a real direction, and give a
converse for gluing on products of curves.
The polar construction below uses the first step of the proof of
\cite[Proposition~3.5, (3.15)]{LiuWan}, which passes from curvature
to a plurisubharmonic dual norm. Keeping track of the twisting exponent in that implication
allows the same obstruction to survive varying finite maps and
changes of rank.

\subsection{Structure of the proof}

We first construct a nef stable rank-two bundle \(H\) on \(\PP^2\)
with \(c_1=4\) and \(c_2=16\), in hyperplane units.
For \(P=\cO(1)\), the threshold \(\delta_P(H)\) of
Section~\ref{sec:threshold} satisfies
\begin{equation}\label{eq:dintro}
 \copyeq{1/16 < delta_P(H) <= 1}{1/16<\delta_P(H)\le1.}
\end{equation}
Pulling back by the coordinate \(m\)-th power map and twisting by one
hyperplane gives an ample bundle with a lower bound
\(m\delta_P(H)-1\) on the necessary curvature correction.

The construction in dimension \(n\) first retains all unordered
pairs of roots of a binary form. A filtration at repeated roots
controls ampleness, and a comparison of two determinants controls
stability. This gives a stable example of rank \(n(n-1)\) with an
obstruction even to nonzero seminorms. To prescribe rank, it suffices
to retain a particular quotient on a plane. For large ranks we impose stability on a moving curve and
keep a quotient of degree one on a separate line. The latter
fixes the boundary of ampleness. In dimension three and rank three
a Chern number rules out a direct reduction of this type.
We use an elementary transformation instead. Three minors verify
the multiplication properties needed for this construction.
The last step pulls the resulting nef bundles back to the
given polarized base and varies the twist independently.
In rank \(n(n-1)\) for \(n\ge3\) the two constructions give
bundles with the same determinant for which the existence of
nonzero plurisubharmonic seminorms on the dual differs
(Corollary~\ref{cor:separation}).
Sections~\ref{sec:convexity} and \ref{sec:converse} give consequences
for projective complements and a converse for curve
correspondences, respectively.

\section{A threshold on the dual bundle}\label{sec:threshold}

\subsection{Seminorms and finite maps}

Let \(P\) be ample on a smooth connected complex projective variety
\(Z\) of positive dimension, and let \(V\) be a vector bundle of
positive rank. In this section fix a smooth Hermitian metric on \(P\)
with positive curvature \(\omega\), with
\(\ddc=(i/2\pi)\partial\bar\partial\). For a local nonvanishing
holomorphic frame \(e\) of \(P^{-1}\) this means
\(\ddc\log\|e\|^2=\omega\).

\begin{definition}\label{def:index}
A family of exponent \(t\in\R\) assigns to each such \(e\) a finite
nonnegative plurisubharmonic function \(N_e\) on the corresponding
part of the total space of \(V^\vee\), a complex seminorm in each
fibre, subject to
\begin{equation}\label{eq:change}
 \copyeq{N_(ge) = abs(g)^t N_e}{N_{ge}=|g|^tN_e.}
\end{equation}
Write \(\delta_P(V)\) for the infimum of the exponents admitting a
family that is not identically zero, and \(\delta_P^+(V)\) when a
norm on every fibre is required. No smoothness or lower semicontinuity
is imposed on these families.
\end{definition}

A basic observation is that \(\log N_e\) is plurisubharmonic, with
the value \(-\infty\) allowed. On a holomorphic disc in \(V^\vee\),
write a harmonic comparison function locally on a disc as
\(\Re h\) with \(h\) holomorphic. Multiplying the dual variable by
\(\exp(-h)\) reduces comparison to the maximum principle for
\(N_e\). This also proves that changing frame in
\eqref{eq:change} preserves plurisubharmonicity. In particular
multiplication by \(\|e\|^\lambda\) raises the exponent by any
\(\lambda\ge0\).

\begin{proposition}\label{prop:index}
Both thresholds are finite and
\(\copyeq{delta_P(V) <= delta_P^+(V)}{\delta_P(V)\le\delta_P^+(V)}\).
The exponents admitting a nonzero family form the closed half-line
starting at \(\delta_P(V)\). With \(\Delta\) denoting either
threshold, for a positive integer \(l\), an integer \(a\), and a
finite surjection \(f:Y\to Z\) between such varieties,
\begin{gather}
 \copyeq{Delta_(P^l)(V) = Delta_P(V)/l}{
 \Delta_{P^l}(V)=\Delta_P(V)/l,}\label{eq:power}\\
 \copyeq{Delta_P(V tensor P^a) = Delta_P(V)-a}{
 \Delta_P(V\otimes P^a)=\Delta_P(V)-a,}\label{eq:twist}\\
 \copyeq{Delta_(f^*P)(f^*V) = Delta_P(V)}{
 \Delta_{f^*P}(f^*V)=\Delta_P(V).}\label{eq:finite}
\end{gather}
If \(V|_T\onto Q\) is a positive-rank bundle quotient on a smooth
connected positive-dimensional subvariety, then
\begin{equation}\label{eq:restrict}
 \copyeq{delta_P^+(V) >= delta_(P|T)^+(Q) >= delta_(P|T)(Q)}{
 \delta_P^+(V)\ge\delta_{P|_T}^+(Q)\ge\delta_{P|_T}(Q).}
\end{equation}
\end{proposition}

\begin{proof}
For \(k\) large, take finitely many generating sections of
\(V\otimes P^k\). The maximum of their absolute evaluations against
\(v\otimes e^k\), \(v\in V^\vee\), gives norms of exponent \(k\).
Conversely choose \(l\) so that \(V^\vee\otimes P^l\) is generated.
Given a nonzero family of exponent \(t\), some section \(s\) of that
twist has \(N_e(s\otimes e^l)\) nonzero somewhere. Its logarithm
minus \((t+l)\log\|e\|\) is global and attains a finite maximum.
If \(t+l<0\) it is strictly plurisubharmonic at the maximum in the
sense of a plurisubharmonic function plus a smooth strictly
plurisubharmonic function, an impossibility.

For closedness let \(t_j\to t\). Divide \(N_{j,e}\) by
\(\|e\|^{t_j}\) and normalize the resulting global function \(U_j\)
to have maximum one on a fixed smooth unit sphere bundle.
Then \(0\le U_j(z,v)\le\|v\|\). Set
\[
 U(z,v)=\limsup_{\substack{j\to\infty\\(z',v')\to(z,v)}}U_j(z',v').
\]
Compactness gives a unit vector where \(U=1\). In each frame,
\(\|e\|^tU\) is the corresponding upper limit of the \(N_{j,e}\)
and is plurisubharmonic. Indeed, translate a small complex line disc
in coordinates to centres realizing the upper limit and apply the
submean inequality and reverse Fatou with the local uniform upper
bound. The upper limit is upper semicontinuous by definition.
The triangle inequality gives a locally uniform Lipschitz bound in
the fibre, so the fibre coordinates may be held fixed along a
realizing sequence. Use the same base sequence for the two summands
of \(v+w\) when estimating the upper limit at \(v+w\).
This proves subadditivity, and absolute homogeneity follows as well.
We do not assert attainment of \(\delta_P^+\).

For the first formula use frames \(e^l\) and local roots of frames.
For the second evaluate on \(v\otimes e^a\) in the twisted dual,
increasing the exponent by \(a\) on passing back to \(V^\vee\).
For the third, pullback gives one inequality. In the reverse direction
take the maximum
\[
 N_e(z,v)=\max_{y\in f^{-1}(z)}N'_{f^*e}(y,v).
\]
It is upper semicontinuous by properness, and preserves seminorms,
nontriviality and, when present, definiteness. To prove the submean
inequality on a disc through \((z,v)\), choose a maximizing point
over its centre. In the fibre product of the base disc with \(Y\)
there is a curve germ through that point mapping onto the disc germ.
Indeed the equations impose at most \(\dim Z\) conditions, and
finiteness gives dimension at most one and excludes vertical curves.
Normalize a branch and choose a parameter with disc coordinate
\(w=u^j\). On this lift the submean inequality is bounded above by
the circular average of the maximum, since the circle is traversed
\(j\) times. This works also for discs inside the branch locus.
Finally restrict to \(Q^\vee\subset V^\vee|_T\) to obtain
\eqref{eq:restrict}. Mere nontriviality on the original total space
would not suffice in this last step.
\end{proof}

\subsection{The curvature implication}

A squared complex Finsler metric \(G(z,\xi)\) is positive and smooth
off the zero section, with \(G(z,a\xi)=|a|^2G(z,\xi)\), and is
extended by zero there. Strong pseudoconvexity means that its vertical
complex Hessian is positive definite off zero.
Use subscripts for blocks of the complex Hessian, and identify
Hermitian matrices with forms using the factor \(i/(2\pi)\).
In the convention of \cite[(2.1)]{LiuWan},
\begin{equation}\label{eq:K}
 \copyeq{K_G = -G^(-1)(G_(z bar(z)) - G_(z bar(xi)) G_(xi bar(xi))^(-1) G_(xi bar(z)))}{
 K_G=-G^{-1}\big(G_{z\bar z}-
             G_{z\bar\xi}G_{\xi\bar\xi}^{-1}G_{\xi\bar z}\big).}
\end{equation}
In a base direction, the expression in parentheses is the minimum
of the Levi form over the vertical component of a lift.
It follows that \(K_{e^{-\phi}G}=K_G+\ddc\phi\).
Indeed at a point one can first subtract a pluriharmonic function
from \(\phi\) to make its value and first derivative zero, since the
removed factor acts by holomorphic scaling in the fibres. For
Hermitian \(G\) this is the curvature evaluated on \(\xi\) and
divided by \(G(\xi)\), as is also seen in a normal frame.

\begin{lemma}\label{lem:polar}
If \(K_G\ge -s\omega\) for a real \(s\), then
\begin{equation}\label{eq:polar}
 \copyeq{N_e(v) = norm(e)^s max_(xi != 0) abs(v(xi))/sqrt(G(xi))}{
 N_e(v)=\|e\|^s\max_{\xi\ne0}\frac{|v(\xi)|}{\sqrt{G(\xi)}}}
\end{equation}
is a family of norms of exponent \(s\). In particular,
\(\bF(V,\omega)\ge\delta_P^+(V)\).
\end{lemma}

\begin{proof}
Replace \(G\) locally by \(\|e\|^{-2s}G\) to reduce to semipositive
curvature. We give the disc argument to specify the regularity needed
for the polar. The maximum on a background unit sphere is continuous,
and the supremum of absolute linear forms gives a norm regardless of
real convexity of the original indicatrix.

At a point of a holomorphic disc \(v(z)\) in the dual where
\(\copyeq{v(0) != 0}{v(0)\ne0}\), choose a maximizer \(\xi_0\). Lift the base disc
holomorphically through \(\xi_0\) with first derivative minimizing the
Levi form at the centre. This is possible by prescribing one jet in
a local trivialization. The Laplacian of \(G(\xi(z))\) there is
nonpositive, hence so is that of its logarithm. The smooth function
\[
 \log|v(z)(\xi(z))|-\tfrac12\log G(\xi(z))
\]
touches the log polar from below there and has nonnegative Laplacian
there. This implies harmonic comparison. Indeed, if comparison on a
disc failed, adding a sufficiently small positive multiple of
\(R^2-|z-z_0|^2\) to the harmonic majorant on a disc of centre
\(z_0\) and radius \(R\) would leave a positive interior maximum
of the difference. A lower touching function at that maximum
contradicts the strict sign of the Laplacian. Exponentiation gives
the required subharmonicity where \(\copyeq{v != 0}{v\ne0}\), and at zeros the
submean inequality follows from nonnegativity.
\end{proof}

In particular, suppose \(L^m\simeq f^*P^k\) for a finite
surjection as in Proposition~\ref{prop:index}, with \(m>0\) and
\(k\ge0\). If \(f^*V\otimes L\) has a metric of curvature at least
\(-s f^*\omega\), then
\begin{equation}\label{eq:rational}
 \copyeq{k/m + s >= delta_P^+(V)}{k/m+s\ge\delta_P^+(V).}
\end{equation}
Indeed insert \(v\otimes\ell\) in the local polar, where
\(\ell^m=f^*(e^k)\). The choice of root is immaterial and the
exponent becomes \(s+k/m\). Apply the finite maximum in the proof
above. No estimate comparing \(f^*\omega\) with a positive form
at ramification points is needed.

\section{A symmetric gluing and a nef bundle on the plane}\label{sec:plane}

\subsection{Four graphs}

Put \(W=\C^2\), \(a=1/\sqrt2\), \(\zeta=a(1+i)\),
\(u=a-i(1+a)\), \(w=1+\sqrt2\). In the construction on
\(S=\PP(W)\times\PP(W)\) use the matrices
\[
 \copyeq{A = [[zeta,0],[0,conj(zeta)]], B = [[u,1],[w,conj(u)]], C = (AB-BA)/sqrt(2w)}{
 A=\begin{pmatrix}\zeta&0\\0&\bar\zeta\end{pmatrix},
 \qquad B=\begin{pmatrix}u&1\\w&\bar u\end{pmatrix},
 \qquad C=\frac{AB-BA}{\sqrt{2w}}.}
\]
Here \(A\) denotes a matrix only in formulas
for this construction. Both \(A,B\) have determinant one, since
\(|u|^2=1+w\), and
\[
 \tr A=\tr B=\sqrt2,\qquad
 \tr(A^{-1}B)=-\sqrt2,\qquad\tr(AB)=2+\sqrt2.
\]
The first three trace values give pairs of distinct primitive eighth
roots as eigenvalues. The last gives real eigenvalues
\(\lambda,\lambda^{-1}\), \(\lambda>1\). No eigenline of \(A\)
is preserved by \(B\).

Let \(K=AB-BA\). Direct multiplication gives \(K^2=2w\id\).
Cayley--Hamilton gives
\(AK+KA=(\tr A)K\) and \(BK+KB=(\tr B)K\), so
\(C^2=\id\), \(CAC=A^{-1}\) and \(CBC=B^{-1}\). Thus in
\[
 \cM=\{\id,C,CA,CB\}
\]
the three nonidentity elements are involutions of determinant
\(-1\). Their pairwise products in one order are \(A,B,A^{-1}B\).

Let \(\Gamma_M\) be the graph of the projective action of \(M\),
and put \(D=\sum_{M\in\cM}\Gamma_M\). Each pair intersects
transversely at two points, since the relative transformation has
distinct eigenvalues and its projective derivative at either
eigenline is their ratio in one order. A triple point on the
diagonal would give eigenvalue \(1\) or \(-1\) for a product of two
different nonidentity involutions. A triple point off the diagonal
would give a common eigenline of \(A\) and \(B\). Thus \(D\) has
bidegree \((4,4)\) and exactly twelve ordinary nodes.
The interchange \(\iota\) of the factors preserves every component.

\subsection{The gluing and its descent}

Let \(L_1=\cO_S(8,0)\), \(L_2=\cO_S(0,8)\). On \(\Gamma_M\) map
\(v^{\otimes8}\) to \((Mv)^{\otimes8}\) on the tautological powers.
At a node the ratio is an eighth power of a relative eigenvalue,
hence one. These maps give an isomorphism
\(\alpha:L_1^{-1}|_D\to L_2^{-1}|_D\), since the local ring of the
two transverse branches is their fibre product over the residue
field. The involutions give \(\iota^*\alpha=\alpha^{-1}\).
Set \(\beta=(\alpha^\vee)^{-1}\) and
\begin{equation}\label{eq:glue}
 G=\{(s_1,s_2)\in L_1\oplus L_2:s_2|_D=\beta(s_1|_D)\}.
\end{equation}
Here and below \(G\) in the gluing denotes a bundle.
For a local equation \(d\) of \(D\) and an invertible lift \(h\) of
\(\beta\), the two vectors \((1,h),(0,d)\) are a basis, also at
the nodes. Projection gives, for \(\{i,j\}=\{1,2\}\),
\begin{equation}\label{eq:proj}
 0\lra K_i\lra G\xrightarrow{\rho_j} L_j\lra0.
\end{equation}
Here \(K_i=L_i(-D)\).
The dual inclusions \(j_i=\rho_i^\vee\) span off \(D\) and
satisfy \(j_2\alpha=j_1\) along \(D\).

Let \(\pi:S\to\Sym^2\PP^1=\PP^2\) be the quotient.
The interchange lifts to \(G\) by interchanging entries.
At a general point of the diagonal, use identical coordinates and
frames on the two factors. Invariant local basis vectors there are
\((1,1)\) and \((z_1-z_2)(1,-1)\). The latter is a basis vector
of \(G\) even on the diagonal, where its image in the ambient
direct sum vanishes. The action on the restriction to the diagonal
is therefore the identity everywhere, including its nodes with the
other graphs. Consequently
\begin{equation}\label{eq:descend}
 H=(\pi_*G)^{\langle\iota\rangle},\qquad \pi^*H\simeq G.
\end{equation}
Indeed one can lift a basis at any fixed point and average the lifts
without changing their values. They form an invariant frame after
shrinking the neighbourhood, and invariant functions descend.
Off the diagonal use either sheet. The invariant summand and the
evaluation map are algebraic, so these local tests give the
algebraic descent as well.

\begin{proposition}\label{prop:nef}
The plane bundle \(H\) is stable and nef, with
\(\copyeq{c_1(H) = 4}{c_1(H)=4}\) and
\(\copyeq{c_2(H) = 16}{c_2(H)=16}\). It is not ample.
\end{proposition}

\begin{proof}
For a map from a smooth projective curve to \(S\) let \(v_1,v_2\)
be the degrees of the two projections. If a quotient line of the
pullback of \(G\) kills either \(K_i\), it is the corresponding
pullback of \(L_j\) and has nonnegative degree. Otherwise its degree
is at least \(\max(4v_1-4v_2,4v_2-4v_1)\), by \eqref{eq:proj}.
The sequences remain exact even on curves contained in \(D\).
The curve criterion gives nefness of \(G\), which descends by the
finite map. Since \(\pi^*\cO(1)=\cO(1,1)\), the first Chern class
is as claimed and the second has degree
\((4,-4)\cdot(0,8)/2=16\). The top self-intersection of the
tautological class is \(c_1^2-c_2=0\). Finally a nonzero map
\(\cO(k)\to H\) with \(k>0\) would pull back to a nonzero map
\(\cO(k,k)\to L_1\oplus L_2\), which is impossible. Rank-one
subsheaves can be replaced by their double duals in this test since
the maps into a bundle extend across codimension two. This gives
stability.
\end{proof}

\subsection{The qualitative obstruction}

Here is a short way to see why the threshold is positive, independent
of the numerical estimates below. Suppose \(N\) is an untwisted
plurisubharmonic seminorm on \(G^\vee\). For \(\copyeq{v != 0}{v\ne0}\), its value on
\(j_i(v^{\otimes8})\) is constant in the unused factor by compactness
and subharmonicity. Call this value \(F_i(v)\). These functions are
plurisubharmonic and absolutely homogeneous of degree eight.
The graphs give \(F_1(v)=F_2(Mv)\) for every \(M\in\cM\).
The diagonal identifies them with one function \(F\), invariant
under \(A\) and \(B\).

Take eigenvectors \(e_+,e_-\) of \(AB\) for
\(\lambda,\lambda^{-1}\). Homogeneity and invariance give zero on
each eigenline. On \(\C^*\) the function
\[
 \copyeq{z |-> F(z^(-1/2)(z e_+ + e_-))}{z\longmapsto F\big(z^{-1/2}(ze_++e_-)\big)}
\]
is independent of the local choice of square root, subharmonic, and
invariant under \(\copyeq{z |-> lambda^2 z}{z\mapsto\lambda^2 z}\). Its maximum on
\(1\le |z|\le\lambda^2\) is a global maximum, so it is constant.
Thus \(F(xe_++ye_-)=c|xy|^4\). For \(c>0\) both \(A\) and \(B\)
preserve the two zero lines as a pair. A matrix interchanging them
has trace zero, so both would fix both lines, a contradiction.
Thus \(F=0\). By the triangle inequality \(N\) vanishes off the
inverse image of \(D\), and the submean inequality on transverse
discs gives vanishing everywhere. Proposition~\ref{prop:index}
now gives \(\delta_{\cO(1)}(H)>0\).

\section{An explicit bound by one real contraction}\label{sec:explicit}

Set \(P=\cO_{\PP^2}(1)\) and \(\delta=\delta_P(H)\).
We prove \eqref{eq:dintro} by controlling the seminorm on complex
directions by its maximum on real directions in one argument.
This allows a contraction chosen only for real vectors to be used
after a complex perturbation of a graph.

\subsection{A real form of the three involutions}

Put \(b^2=(\sqrt2-1)/3\), \(a_0^2=1+b^2\), with \(a_0,b>0\).
For \(\theta_j=j\pi/3\), \(0\le j\le2\), set
\[
 \copyeq{R_theta = [[cos(2theta),sin(2theta)],[sin(2theta),-cos(2theta)]], J = [[0,-1],[1,0]], M_j = a_0 R_(theta_j) + bJ}{
 R_\theta=\begin{pmatrix}\cos 2\theta&\sin 2\theta\\
                    \sin 2\theta&-\cos 2\theta\end{pmatrix},
 \qquad J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
 \qquad M_j=a_0R_{\theta_j}+bJ .}
\]
Anticommutation of \(R_\theta,J\) gives involutions of determinant
\(-1\). The trace of a product of two distinct ones is
\(-a_0^2-2b^2=-\sqrt2\). Hence \(A'=-M_0M_1\) and
\(B'=-M_0M_2\) have the same three traces for \(A',B',(A')^{-1}B'\)
as \(A,B,A^{-1}B\). Diagonalize \(A'\) in the prescribed order.
The two trace equations determine the diagonal entries of \(B'\)
as \(u,\bar u\), and the off-diagonal entries have product \(w\).
Diagonal conjugation makes the upper right entry one. In these
coordinates \(M_0\) and \(C\) both invert \(A,B\), so their product
is a scalar by the description of \(A,B\). They differ by a sign.
This identifies the three graphs and their eighth-power gluings,
since signs disappear and simultaneous conjugation induces a
projective coordinate change preserving \(P\).

For every real unit vector \(x=(\cos\varphi,\sin\varphi)\) one has
\begin{equation}\label{eq:contract}
 \copyeq{min_j norm(M_j x) < 47/50}{\min_j\|M_jx\|<47/50.}
\end{equation}
Indeed the least of the three numbers
\(\langle R_{\theta_j}x,Jx\rangle=\sin(2\theta_j-2\varphi)\)
is at most \(-1/2\). Thus the minimum squared norm is at most
\(1+2b^2-a_0b\). The inequalities
\(0.138<b^2<0.139\) and \(a_0b>0.395\) make this less than
\(0.883<(47/50)^2\). Also \(\|M_j\|\le a_0+b<3/2\), so the
least singular value exceeds \(2/3\).

\subsection{A bound from a real circle}

\begin{lemma}\label{lem:real}
Let \(f\) be a nonnegative plurisubharmonic function on
\(\C^2\sm\{0\}\), absolutely homogeneous of degree \(p>0\), bounded
by \(D_0\) on the real unit circle. In the orthonormal basis
\(b_\pm=(1,\pm i)/\sqrt2\), one has
\[
 f(\xi b_++\eta b_-)\le
 D_0\big(\sqrt2\max(|\xi|,|\eta|)\big)^p .
\]
In particular, for real orthonormal \(x,y\), \(l>0\) and \(z\in\C\),
\(f(lx+zy)\le D_0(l+|z|)^p\).
\end{lemma}

\begin{proof}
Factor out the coefficient of larger modulus. On the boundary of
the unit disc the remaining vector \(b_++z b_-\), or its reverse,
is a complex multiple of a real unit vector with multiplier of
modulus \(\sqrt2\). Use the subharmonic maximum principle.
Each real unit vector has coordinates of modulus \(1/\sqrt2\)
in this basis, which proves the second statement.
\end{proof}

\begin{theorem}\label{thm:delta}
The stable nef plane bundle in \eqref{eq:descend} satisfies
\begin{equation}\label{eq:delta}
 \copyeq{1/16 < delta_(O(1))(H) <= 1}{1/16<\delta_{\cO(1)}(H)\le1.}
\end{equation}
\end{theorem}

\begin{proof}
Suppose a nonzero family of exponent \(0\le t\le1/16\) exists on
\(H^\vee\). Pull it back by \(\pi\). Using the tautological frame
over nonzero vectors \(u,v\in\C^2\), define
\[
 F_1(u,v)=N_{u\otimes v}\big(j_1(u^{\otimes8})\big),\qquad
 F_2(u,v)=N_{u\otimes v}\big(j_2(v^{\otimes8})\big).
\]
They are plurisubharmonic by the frame rule and have respective
bidegrees \((8+t,t)\), \((t,8+t)\) in absolute homogeneity.
Interchange gives \(F_2(u,v)=F_1(v,u)\). At \(v=M_ju\) they agree.

The maximum of \(F_1\) with \(u\) a \emph{real} unit vector and
\(v\) an arbitrary complex unit vector is positive. If it were zero,
Lemma~\ref{lem:real} applied to the first argument would give
\(F_1=0\), hence \(F_2=0\), and the two inclusions force the family
to vanish as in Section~\ref{sec:plane}. Normalize this maximum to
one. Fix a real unit \(u\) at which it is attained for some
second argument. Choose \(M\) by \eqref{eq:contract} and write
\(Mu=lx\) with \(x\) real unit, \(2/3<l<47/50\). Complete \(x\)
to a real orthonormal basis \(x,y\) and put \(v(z)=lx+zy\).
For all \(z\), the normalization and Lemma~\ref{lem:real} give
\begin{equation}\label{eq:perturb}
 F_1(u,v(z))\le(l^2+|z|^2)^{t/2},\qquad
 F_2(u,v(z))\le(l+|z|)^{8+t}.
\end{equation}

Set \(R=9/50\) and \(\rho=3/1000\). The holomorphic difference
\[
 j_1(u^{\otimes8})-j_2(v(z)^{\otimes8})
\]
vanishes at zero as a section of the dual bundle along the disc,
so division by \(z\) gives a holomorphic section. On \(|z|=R\)
its seminorm in the frame \(u\otimes v(z)\) is bounded above by
\[
 \frac{1+(47/50+R)^9}{R}<21 ,
\]
since \((47/50)^2+R^2<1\). The maximum principle and triangle
inequality now give
\begin{equation}\label{eq:upper}
 \copyeq{max_(abs(z)<=rho) F_1(u,v(z)) <= (47/50+rho)^8 + 21 rho < 69/100}{
 \max_{|z|\le\rho}F_1(u,v(z))
 \le (47/50+\rho)^8+21\rho <69/100 .}
\end{equation}
The division uses only the equality at the graph and also works at
its nodes.

For the opposite bound denote the maximum in \eqref{eq:upper} by
\(D_1\). Write any complex unit vector as \(aMu+by\), with
\(|a|\le3/2\), \(|b|\le1\). If \(|b|\le\rho|a|\), then
\(F_1(u,aMu+by)\le(3/2)^tD_1\). Otherwise apply the maximum
principle to \(\copyeq{xi |-> F_1(u,y+xi Mu)}{\xi\mapsto F_1(u,y+\xi Mu)}\) on
\(|\xi|\le1/\rho\), at \(\xi=a/b\). Factoring out \(\xi\) on
the boundary gives a bound \(\rho^{-t}D_1\), and multiplication
by \(|b|^t\) cannot increase it. The fixed \(u\) attains one, so
\[
 D_1\ge\rho^t\ge\rho^{1/16}>69/100,
 \qquad\text{since }(69/100)^{16}<3/1000 .
\]
This contradicts \eqref{eq:upper}. Closedness in
Proposition~\ref{prop:index} gives the strict lower bound.

For the upper bound, \(H(1)\) even has enough sections to
generate it, as we now check. Riemann--Roch gives
\(\chi(H(k))=k(k+7)\). A section of \(H(k)\) for \(k\le0\) would
give a seminorm by absolute evaluation, contrary to the lower bound.
Since \(H^\vee\simeq H(-4)\), Serre duality identifies
\(H^2(H(k))^\vee\) with \(H^0(H(-k-7))\). In particular
\begin{equation}\label{eq:planeh}
 \copyeq{h^0(H) = h^1(H) = h^2(H(-1)) = 0, h^1(H(-1)) = 6}{
 h^0(H)=h^1(H)=h^2(H(-1))=0,\qquad h^1(H(-1))=6.}
\end{equation}
The vanishings of \(H^1(H)\) and \(H^2(H(-1))\) are precisely
the generation criterion for \(H(1)\) recalled at the start of
Section~\ref{sec:pullback}. Absolute evaluation gives the upper
bound, even for \(\delta_P^+(H)\).
\end{proof}

\section{Stability under pullback and the surface family}\label{sec:pullback}

Write \(P=\cO(1)\) on the projective space under consideration.
We use the following generation criterion. A bundle \(Y\) on
\(\PP^n\) is generated by global sections if
\(H^i(Y(-i))=0\) for \(1\le i\le n\). Indeed its restriction
to any hyperplane satisfies the same criterion by the restriction
sequence, and sections there lift by \(H^1(Y(-1))=0\).
Induct on dimension, using a hyperplane through each point.

Generation of \(V(h)\) for \(h\ge0\) gives
\(\bH(V,\omega)\le h\) for every positive curvature form of \(P\).
Equip the twist with a quotient metric from a trivial flat bundle
and untwist using the chosen metric on \(P\). The quotient metric
is Griffiths semipositive, as the dual is a subbundle with the
induced metric. This argument works with any ample line bundle.

\begin{lemma}\label{lem:stable}
Let \(f:X\to\PP^n\) be a finite surjection from a smooth
connected complex projective variety. If \(E\) is slope-stable on
\(\PP^n\), then \(f^*E\) is slope-stable for \(f^*P\).
\end{lemma}

\begin{proof}
This is a case of Biswas--Das--Parameswaran
\cite[Theorems~1.2 and 2.5]{BDP}, since projective space has
trivial \'etale fundamental group. We include the argument in this
case to make explicit the role of branching.

Take the normalization \(u:Y\to\PP^n\) in a Galois closure with
group \(J\). Use pullback polarizations. Saturated subsheaves of a
bundle are recovered by intersecting the bundle with their generic
subspaces. Over codimension-one points of a normal variety they are
direct summands locally. Thus pulling back their generic subspaces
and saturating multiplies degrees by the degree of a finite cover,
by the projection formula. Conversely a \(J\)-invariant saturated
subsheaf of \(u^*E\) descends in this sense by Galois descent of
subspaces over the function field. There is no divisorial change on
pulling the saturation downstairs back up.

The bundle \(u^*E\) is semistable. Otherwise its saturated subsheaf
of maximal slope and then maximal rank is unique and descends,
contradicting stability. Here existence follows by bounding degrees
above using an embedding into a sum of positive line bundles and
taking determinants, with ranks bounded. Uniqueness follows by
adding two such subsheaves and using the degree formula for their
sum and intersection.

If \(u^*E\) is not stable, take a proper saturated subsheaf \(T\) of
equal slope and least positive rank. It is stable. For \(\copyeq{jT != T}{jT\ne T}\)
the generic spaces of \(T,jT\) intersect trivially, since a nonzero
intersection would have smaller slope and the sum would violate
semistability. The sum is saturated in codimension one as well,
since divisorial gain on saturation would strictly raise its slope.
Thus their fibres are disjoint subspaces at a general point of each
divisor. An inertia element acts trivially on the ambient fibre at
such a point of its divisor and must therefore fix \(T\).

The inertia groups generate \(J\). Quotienting by the normal subgroup
they generate leaves a connected cover \'etale outside a set of
complex codimension at least two. Its base is simply connected, as
one can move a loop and a filling disc off the exceptional set by
transversality to a smooth stratification. Hence the remaining
cover has degree one. Now \(T\) descends, contradicting stability
of \(E\). Stability upstairs implies stability on the intermediate
variety \(X\) by the same degree calculation.
\end{proof}

We also use two elementary positivity facts. An extension of nef bundles
is nef. On a test curve a quotient line receives a nonzero map from
one of the successive quotients, with image a line bundle of
nonnegative degree. Also, twisting a nef bundle by an ample line
bundle gives an ample bundle. On its projectivized dual the
tautological class is nef and relatively ample. Adding a sufficiently
large multiple of the base class gives an ample class, and convex
combination with the original nef class gives the assertion.

Choose a very ample power \(L=A^{\otimes a}\) and \(n+1\) general
sections to give \(g:X\to\PP^n\). Their common zero locus is empty
by dimension, and no curve can be contracted since \(g^*P=L\).
Therefore \(g\) is finite surjective. On a surface take any
endomorphism \(h_m\) of the plane given by forms of degree \(m\ge1\)
without a common zero, and let
\[
 f=h_m\circ g,\qquad E_m=f^*H\otimes L .
\]

\begin{corollary}\label{cor:surface}
The bundles \(E_m\) are \(A\)-stable and ample. With \(\copyeq{D = c_1(L)}{D=c_1(L)}\),
\begin{equation}\label{eq:surface}
 \copyeq{c_1(E_m) = (4m+2)D, c_2(E_m) = (16m^2+4m+1)D^2}{
 c_1(E_m)=(4m+2)D,\qquad c_2(E_m)=(16m^2+4m+1)D^2.}
\end{equation}
For any positive curvature form \(\omega_L\) of \(L\),
\begin{equation}\label{eq:surfacebound}
 \copyeq{m delta - 1 = delta_L(E_m) <= b_F(E_m,omega_L) <= b_H(E_m,omega_L) <= m-1}{
 m\delta-1=\delta_L(E_m)\le\bF(E_m,\omega_L)
 \le\bH(E_m,\omega_L)\le m-1.}
\end{equation}
In particular for \(m\ge16\) there is no nonzero
plurisubharmonic seminorm on \(E_m^\vee\).
\end{corollary}

\begin{proof}
Use Proposition~\ref{prop:nef} and Lemma~\ref{lem:stable}, noting that
taking a positive power of the polarization or twisting the bundle
does not change stability. The Chern formulas follow from
\(f^*P=L^m\). Apply Proposition~\ref{prop:index},
Lemma~\ref{lem:polar} and Theorem~\ref{thm:delta}. For the
last inequality use generation of \(E_m\otimes L^{m-1}=f^*(H(1))\).
\end{proof}

\section{Symmetric products and the cost of ramification}\label{sec:sym}

\subsection{An ordered-root filtration}

Identify \(\PP^n\) with effective divisors of degree \(n\) on \(\PP^1\).
Let \(B=(\PP^1)^n\) and let \(\sigma:B\to\PP^n\) forget the order.
Then \(\sigma^*P=\cO_B(1,\ldots,1)\). Write \(\Delta_{ij}\) for
the divisor \(x_i=x_j\). A permutation \(\tau=(j_1,\ldots,j_n)\)
acts by \(\copyeq{(x_1,...,x_n) |-> (x_(j_1),...,x_(j_n))}{(x_1,\ldots,x_n)\mapsto(x_{j_1},\ldots,x_{j_n})}\).

\begin{lemma}\label{lem:filtration}
For any bundle \(V\) on \(B\), the bundle \(\sigma^*\sigma_*V\)
has a filtration by subbundles with one quotient for each permutation,
of the form
\begin{equation}\label{eq:filtration}
 \copyeq{tau^* V twisted by minus the sum of Delta_(j_a,j_b) for a < b with j_a > j_b}{
 \tau^*V\otimes\cO_B\left(-\sum_{\substack{a<b\\ j_a>j_b}}
                       \Delta_{j_a j_b}\right).}
\end{equation}
Consequently, if \(V\) is nef, then \((\sigma_*V)(n-1)\) is nef.
\end{lemma}

\begin{proof}
Choosing one root of a divisor of degree \(l\) is finite flat of
degree \(l\). In a chart avoiding infinity the algebra is
\(\cO[t]/(F(t))\) for a monic polynomial of degree \(l\), and
division by \(T-t\) recovers the residual polynomial in \(T\).
Iteration gives finite flatness of \(\sigma\). Finite pushforward
commutes with base change, and finite flat pushforward preserves
local freeness.

After base change by \(\sigma\), a second ordering is to be chosen
over \(B\). The first choice is parametrized by the Cartier divisor
\(\sum_j\Gamma_j\) in \(B\times\PP^1\), where \(\Gamma_j\) has
equation \(t=x_j\). This description retains the nonreduced fibres.
The further choices are finite flat over this divisor. Push the
pullback of \(V\) from the second ordering down to the divisor,
obtaining a locally free sheaf there.

For effective Cartier divisors \(U,W\), multiplication by a local
equation for \(U\) gives
\[
 0\lra\cO_W(-U)\lra\cO_{U+W}\lra\cO_U\lra0 .
\]
Use this sequence on the partial sums of graphs in increasing
index order, tensoring with the locally free sheaf just obtained.
The piece for \(\Gamma_j\) is twisted by
\(-\sum_{i<j}\Delta_{ij}\). On it the remaining list omits exactly
\(j\), by monic division, even when the selected value is repeated.
Continue with the residual list in increasing original index order.
Exact finite pushforward and the projection formula give
\eqref{eq:filtration}, since a smaller label still available when a
larger one is chosen accounts for one inversion. All quotients are
locally free.

Each diagonal has degree one on each of its two coordinates.
At most \(n-1\) are subtracted per coordinate. After the indicated
twist every quotient is a nef bundle tensored by a globally generated
line bundle. Nefness follows by extensions and finite descent.
\end{proof}

\subsection{Selecting two roots}

For \(n\ge3\) let \(Z=\PP^2\times\PP^{n-2}\), and factor
\(\sigma=a\circ b\), with \(b:B\to Z\) symmetrizing the first two
and remaining roots separately and \(a:Z\to\PP^n\) adding the two
divisors. The map \(a\) is finite with \(a^*P=\cO_Z(1,1)\).
The invariant summand of \(b_*\cO_B\) is \(\cO_Z\), split by
averaging. Thus \(a_*U\) is a summand of \(\sigma_*b^*U\) for any
bundle \(U\) on \(Z\). In particular it is locally free of rank
\(\binom n2\rk U\), and \((a_*U)(n-1)\) is nef for \(U\) nef.

Take \(h_m\) as in Corollary~\ref{cor:surface} and define
\begin{equation}\label{eq:V}
 U_m=\mathrm{pr}_1^*h_m^*H,\qquad W_m=a_*U_m,\qquad
 V_{n,m}=W_m(n),\qquad R_n=n(n-1).
\end{equation}
Fixing the second divisor identifies a plane
\(\Lambda\subset\PP^n\), since multiplication by a fixed form
is linear. Evaluation \(a^*W_m\onto U_m\) is surjective, by
multiplication for finite algebras. Its restriction gives
\begin{equation}\label{eq:planequot}
 \copyeq{V_(n,m) restricted to Lambda surjects onto Q = (h_m^* H)(n)}{
 V_{n,m}|_\Lambda\onto Q=(h_m^*H)(n).}
\end{equation}

\begin{theorem}\label{thm:sym}
The bundle \(V_{n,m}\) is ample of rank \(R_n\). For
\(\copyeq{c_n = max(n-2,2)}{c_n=\max(n-2,2)}\),
\begin{equation}\label{eq:costsym}
 \copyeq{m delta - n <= delta_P(V_(n,m)) <= m delta - n + c_n}{
 m\delta-n\ \le\ \delta_P(V_{n,m})\ \le\ m\delta-n+c_n.}
\end{equation}
In particular the threshold divided by \(m\) tends to \(\delta\),
also after any finite surjective pullback with its induced
polarization. For \(m\ge2\) the bundle \(W_m(m)\) is globally
generated.
\end{theorem}

\begin{proof}
Nefness of \(W_m(n-1)\) proves ampleness after the last twist.
It remains to bound \(\delta_P(W_m)\).

A nonzero family on \(W_m^\vee\) cannot be supported over the
discriminant, by the submean inequality on discs. At a point with
distinct roots the fibre splits over the choices of two roots.
By the triangle inequality the restriction to one dual summand is
nonzero somewhere. Such a summand is the dual of evaluation on
\(Z\). Restricting further to the first factor through that point
gives a nonzero family for \(h_m^*H\), so the exponent is at least
\(m\delta\). This argument uses all choices of plane, since a single
prescribed quotient could kill a degenerate seminorm.

In the other direction let \(D_a\subset Z\) be the resultant divisor
where the two forms share a root. The product over cross pairs of
the determinants of their root vectors gives
\(\cO_Z(D_a)=\cO_Z(n-2,2)\), with order one at a general point.
Over distinct roots the projection of the pulled-back dual to the
chosen summand gives a rational map that extends to
\begin{equation}\label{eq:meromorphic}
 a^*(W_m^\vee)\lra U_m^\vee(D_a).
\end{equation}
In fact at coprime factors the chosen sheet is isolated and
unramified, even if one factor has repeated roots. This follows
from uniqueness of the local splitting into two coprime factors,
or by differentiating multiplication. At a general point of \(D_a\)
only one cross pair coincides. In a trivialization over the local
double cover, evaluation of \(1,t\) at the two roots gives rows
\((1,t_1),(1,t_2)\). The inverse transpose has only a simple pole
at \(t_1=t_2\). These codimension-one tests give \eqref{eq:meromorphic}
by normality.

Multiply this map by a nonzero section of
\(\cO_Z(c_n-n+2,c_n-2)\) to give target
\(U_m^\vee\otimes a^*P^{c_n}\).
The threshold of \(U_m\) for \(a^*P\) is \(m\delta\). Restrict to a
slice on which a given family is nonzero for the lower bound.
For the upper bound multiply a minimizing family on the first factor
by the norm of the dual frame on the other factor raised to
\(m\delta\), using a positive metric and the log argument in
Section~\ref{sec:threshold}. Contract the output of the multiplied
map with \(e^{c_n}\), for a local frame \(e\) of \(a^*P^{-1}\),
and apply this family. The result has exponent \(m\delta+c_n\).
It is nonzero because the map is generically surjective and the
original family cannot be supported over a proper analytic subset.
Finite descent and twisting give \eqref{eq:costsym}.

For generation, the sections of \(H(1)\) give after pullback,
twisting on the second factor and finite pushforward a surjection
\[
 H^0(H(1))\otimes a_*\cO_Z(0,m)\onto W_m(m).
\]
Apply the generation criterion of Section~\ref{sec:pullback} to
\(a_*\cO_Z(0,m)\). It is locally free, and the groups in question
are \(H^i(Z,\cO_Z(-i,m-i))\) for \(1\le i\le n\). For \(i=1,2\)
all cohomology on the first factor vanishes. For \(i\ge3\) only the
second cohomology on that factor can contribute, so the other factor
would require degree \(i-2>0\). By the cohomology of projective
space this forces \(i=n\) and \(m-n\le-(n-1)\), impossible for
\(m\ge2\). This proves generation without a ramification correction
in the twist \(m\).
\end{proof}

\subsection{Stability by exchanging one pair}

For the following result choose \(h_m\) induced by
\(\copyeq{[s:t] |-> [s^m:t^m]}{[s:t]\mapsto[s^m:t^m]}\) on each of the two roots. Commutation
with \(\pi\) gives \(h_m^*P=P^m\).

\begin{theorem}\label{thm:stablepairs}
In hyperplane units \(\copyeq{c_1(W_m) = (n-1)(4m-2(n-2))}{c_1(W_m)=(n-1)(4m-2(n-2))}\).
The bundles \(W_m,V_{n,m}\) are stable provided
\begin{equation}\label{eq:stablepairs}
 \copyeq{4m > 2(n-2)(n(n-1)-1)}{4m>2(n-2)(R_n-1).}
\end{equation}
If also \(m\ge16n\), the dual of \(V_{n,m}\) has no nonzero
plurisubharmonic seminorm, a property preserved by finite
surjective pullback.
\end{theorem}

\begin{proof}
We work on \(B\) with multidegrees \(d_i(T)\), the entries of
\(\det T\) for a torsion-free sheaf \(T\). Write \(d(T)=\sum_i d_i(T)\).
This is proportional to degree for \(\sigma^*P\). A nonzero map
of lines bounds every entry by the corresponding target entry.
For a pair \(e=\{i,j\}\), let \(G_{e,m}\) be \(G\) pulled back by
the two individual power maps on coordinates \(i,j\).
The evaluations give a generically invertible map
\begin{equation}\label{eq:evaluation}
 \sigma^*W_m\lra\bigoplus_e G_{e,m}.
\end{equation}
It is an injection of sheaves. The determinant of each block on
the right has multidegree \(4m\) in its two coordinates and zero
elsewhere.

At a general point of \(\Delta_{ij}\), pairs containing both or
neither of \(i,j\) are fixed by the transposition. Pairs containing
exactly one occur in \(n-2\) interchanged pairs of sheets. Each
local double cover contributes one Vandermonde factor \(x_i-x_j\)
per bundle coordinate as in the proof of
Theorem~\ref{thm:sym}. Thus the determinant divisor is
\(2(n-2)\sum_{i<j}\Delta_{ij}\), since the higher collisions have
codimension at least two. This gives the formula for \(c_1(W_m)\)
and
\[
 d(\sigma^*W_m)/R_n=4m-2(n-2).
\]

Let \(T\) be the pullback of a subsheaf of rank \(0<s<R_n\) of
\(W_m\). Flatness permits its inclusion in \eqref{eq:evaluation}.
We claim
\begin{equation}\label{eq:loss}
 \copyeq{d(T) <= 4m(s-1)}{d(T)\le4m(s-1).}
\end{equation}
A rank-one subsheaf of a block has \(d\le0\). If its projections
to both line bundles in \eqref{eq:glue} are nonzero, all its entries
are at most zero by comparing with both. Otherwise it maps to one
of the \(K_i\) in \eqref{eq:proj}, of total degree zero after
pullback. These tests use double duals. A rank-two subsheaf of a
block has \(d\le8m\), by its determinant.

Order the blocks and project \(T\) successively, projecting the
remaining kernel at each step. Ranks and degrees add over these
torsion-free images. If some ordering yields even one rank-one
image, the preceding estimates give \eqref{eq:loss}. Otherwise
all projections onto subsets of blocks have even rank over the
function field. Select a set \(I\) of \(s/2\) pairs giving a
generic isomorphism by retaining the steps increasing rank by two.
The permutation action on \(B\) preserves the pulled-back subsheaf
and permutes the blocks transitively. Thus every single block
projection is nonzero. Choose \(\copyeq{e not in I}{e\notin I}\). In the coordinates
given by \(I\), some component from \(f\in I\) to \(e\) is nonzero.
Its rank is precisely the increase on adding \(e\) after
\(I\sm\{f\}\), hence two. Therefore
\(I'=(I\sm\{f\})\cup\{e\}\) gives a second generic isomorphism.
Their determinants bound each entry by
\[
 d_i(T)\le4m\min\{\deg_I(i),\deg_{I'}(i)\},
\]
where the degrees count incident pairs. At least one vertex loses
an incidence in this exchange. The sum of the minima is at most
\(s-1\), proving \eqref{eq:loss}. Now \(d(T)/s\le4m-4m/s\), so
\eqref{eq:stablepairs} gives the strict slope inequality.
The remaining assertions follow by twisting,
Theorem~\ref{thm:sym} and Proposition~\ref{prop:index}.
\end{proof}

\section{Prescribing the rank by restriction to curves}\label{sec:rank}

We now preserve a rank-two quotient, while allowing general
seminorms to vanish on its dual. The relevant obstruction in this
section is \(\delta_P^+\). We use the following elementary slope
test on projective space. If \(\rk E=r\), \(c_1(E)=c\) and
\(\gcd(c,r)=1\), it suffices to prove semistability. A rank \(s\)
subsheaf of first degree \(b\) gives a nonzero map
\(\cO(b)\to\bigwedge^s E\), first outside codimension two and then
everywhere. If its restriction to a degree \(D\) curve is nonzero
and \(E\) there splits into lines of the same degree, then
\(Db\le sDc/r\). For \(0<s<r\) equality is excluded.

\subsection{All ranks on the plane}

\begin{proposition}\label{prop:allplane}
For each \(r\ge2\) and all sufficiently large integers \(m\)
there is a stable ample bundle \(E\) of rank \(r\) on \(\PP^2\)
with a quotient \(\copyeq{E_2 = (f^*H)(1)}{E_2=(f^*H)(1)}\)
for a finite endomorphism \(f\) with
\(\copyeq{f^*P = P^m}{f^*P=P^m}\).
The twist \(E(-1)\) is nef and not ample, \(E(m-1)\) is globally
generated and
\[
 \copyeq{delta_P^+(E) >= m delta - 1, c_1(E) = 4m + O_r(1)}{
 \delta_P^+(E)\ge m\delta-1,\qquad c_1(E)=4m+O_r(1).}
\]
For \(r=2\) one can take \(\copyeq{E = E_2}{E=E_2}\)
for every \(m\ge1\).
\end{proposition}

\begin{proof}
The rank-two case is Corollary~\ref{cor:surface}. We give the
incidence argument for the special case of Grauert--M\"ulich
\cite{GM} needed here, namely that
\(H|_\ell\simeq\cO_\ell(2)^2\) on a general line. Otherwise the larger
degree \(a\) in the generic splitting satisfies \(a\ge3\).
On the incidence variety \(I\) of points on lines let \(p\) be
projection to points and \(q\) to lines. Over the open set of
constant generic splitting the unique maximal line on each
\(q\)-fibre defines a line subbundle of \(p^*H\), by base change
and evaluation after twisting by \(p^*\cO(-a)\).
Differentiate its map to \(\PP(H)\) in the directions along \(p\).
On a \(q\)-fibre the relative tangent of \(p\) is \(\cO(-1)\),
the kernel of the evaluation of the two infinitesimal motions of
the line at the point, \(\cO^2\to\cO(1)\).
The differential maps it to \(\cO(4-2a)\) and is zero.
Hence the line is constant on the open part of a general pencil
through a point. It defines a rational line in \(H\). Its saturation
agrees with the original maximal subline on a general line, since
one may avoid the finite non-subbundle locus and both subbundles
agree generically there. This contradicts stability.

For \(r\ge3\) fix a smooth plane curve \(C\) of degree
\(D=\mathrm{lcm}(2,\ldots,r)\). For \(m\ge\max(16,D)\) choose \(f\) mapping
\(C\) into such a line \(\ell\). In coordinates with third entry
zero on \(\ell\), use a nonzero multiple of the equation of \(C\)
of degree \(m\) as third entry. Choose the other two forms of degree \(m\) with
no common zero on the divisor of the third. This is possible by
incidence, since two vanishing conditions are imposed at each
point of a curve. This defines a finite map.
Then
\[
 E_2|_C=\cO_C(2m+1)^{\oplus2},\qquad H^0(E_2)=0,
\]
the vanishing following from \eqref{eq:surfacebound} by absolute
evaluation. This also gives vanishing after any nonpositive twist.

For \(3\le j\le r\) we construct extensions
\begin{equation}\label{eq:planeext}
 0\lra\cO(a_j)\lra E_j\lra E_{j-1}\lra0.
\end{equation}
Take \(a_3>D\) and \(a_{j+1}\ge a_j+D+1\), all bounded in terms of
\(r\), adjusting the last by at most \(r-1\) to ensure
\(c_1(E_r)\equiv1\bmod r\). Write \(c_j=4m+2+\sum_{i=3}^j a_i\).
Inductively require \(E_j|_C\) to split into lines of equal degree
\(Dc_j/j\), an integer. Choose \(j\) lines of this degree with
product \(\det(E_{j-1}|_C)\otimes\cO_C(a_j)\), determining the last
from the others. The difference from the old summand degree, old
minus new, is \(4Dm/(j(j-1))+O_r(1)\). The bounded adjustments are
uniform in \(m\). Thus for large \(m\) every Hom line from a new
to an old summand has degree at least twice the genus of \(C\)
and is globally generated by duality. A general map from the new sum to
\(E_{j-1}|_C\) is surjective, since the locus of failure at a given
point has codimension two in the parameter space. Its kernel is
\(\cO_C(a_j)\) by determinants.

The extension on \(C\) lifts to the plane, because the cokernel of
restriction on the corresponding \(H^1\) maps injectively into
\[
 H^2(E_{j-1}^\vee(a_j-D))\simeq
 H^0(E_{j-1}(D-a_j-3))^\vee=0 .
\]
Use \eqref{eq:planeext} for the earlier steps, the gaps among the
\(a_i\), and the vanishing for \(E_2\). Twisting by \(-1\) leaves an extension of nef
bundles at each step, so \(E_r(-1)\) is nef. Its quotient \(f^*H\)
is not ample. Twisting back gives ampleness of \(E_r\).
Moreover the sections of \(E_{j-1}(m-1)\) all lift, since
\(H^1(\cO(a_j+m-1))=0\). The kernel is generated, as is
\(E_2(m-1)=f^*(H(1))\), so generation follows by induction.

For the slope test, if a nonzero determinant map vanishes on \(C\),
divide by its equation, replacing \(b\) by \(b+D\), until the
restriction is nonzero. This stops since sections of a fixed bundle
vanish for sufficiently negative twists. The test gives stability
and restriction to the quotient \(E_2\) gives the bound by
\eqref{eq:restrict}.
\end{proof}

\subsection{Retaining a quotient on a plane}

\begin{proposition}\label{prop:alllarge}
Let \(n\ge3\), \(r\ge\max(n,4)\) and \(m\ge16n\).
There exists a stable ample bundle \(E\) of rank \(r\) on \(\PP^n\)
with \(E|_\Lambda\onto Q\) as in \eqref{eq:planequot}. It satisfies
\[
 \copyeq{delta_P^+(E) >= m delta - n > 0, c_1(E) > r}{
 \delta_P^+(E)\ge m\delta-n>0,\qquad c_1(E)>r.}
\]
One can arrange that \(E(-1)\) is nef and not ample, that it
has a nonzero section, and that \(E(m-n)\) is globally generated.
\end{proposition}

\begin{proof}
Write \(\copyeq{i: Lambda into P^n}{i:\Lambda\hookrightarrow\PP^n}\). First observe that for an
ample bundle \(V\) of rank \(N\) with \(V|_\Lambda\onto Q\), and
\(\max(n,4)\le r'\le N\), we can take a quotient of rank \(r'\)
retaining the indicated surjection. Set
\(\cF=\ker(V\to i_*Q)\). For \(t\) sufficiently large
\(\cF(t)\) is generated by its sections. In the fibre of \(V(t)\)
their image has dimension \(N\) off \(\Lambda\) and \(N-2\) on
\(\Lambda\), by right exactness. Choose \(N-r'\) columns from such
spaces, allowing different large twists. The codimensions of failure
of independence at a fixed point are respectively
\(r'+1>n\) and \(r'-1>2\) for a nonempty set of columns. Incidence
over the two strata gives independence everywhere for general
columns. The quotient by the resulting subbundle is ample and
retains the surjection. Starting with \(V_{n,m}\) we obtain \(V_0\)
of rank \(r_0=\max(n,4)\).

To impose stability, place the following curve \(C\) in a linear
three-space and move by a general projectivity:
\[
 \copyeq{[s:t] |-> [s^r:s^(r-1)t:s t^(r-1):t^r]}{[s:t]\longmapsto [s^r:s^{r-1}t:st^{r-1}:t^r].}
\]
It is a smooth rational curve of degree \(r\), as seen from the first
and last pairs of coordinates. It meets \(\Lambda\) transversely
in finitely many points for \(n=3\) and misses it for \(n\ge4\).
Write \(\cO_C[d]\) for degree \(d\) on its parameter line.
The Euler sequence gives
\begin{equation}\label{eq:tangent}
 T_{\PP^n}|_C\simeq
 \cO_C[r+1]^{\oplus2}\oplus\cO_C[2r-2]\oplus
 \cO_C[r]^{\oplus(n-3)} .
\end{equation}
In fact the adjacent relations on the four monomials have degrees
\(1,r-2,1\), with entries \(t^k,-s^k\) in consecutive rows.
The columns are independent everywhere and span the kernel of
evaluation on those coordinates. Add the trivial relations from
unused coordinates, dualize and twist by degree \(r\).

Add to \(V_0\) a finite direct sum of copies of \(T_{\PP^n}\)
and \(\cO(1)\), obtaining \(V\). These are ample by the Euler
sequence and the added summands map to zero in \(Q\).
We specify how many are needed by partitioning the rows of a
splitting of \(V|_C\) into \(r\) groups. Put the \(r_0\) rows
of \(V_0|_C\) first in separate groups. In each of the first
\(r-1\) groups add sufficiently many rows of degree \(r+1\) from
\eqref{eq:tangent} to make its degree sum \(1\bmod r\).
Use enough tangent bundles to supply these rows, putting every
unused tangent row in the last group. Its sum is also \(1\bmod r\)
since the total degree is divisible by \(r\). Add degree-\(r\)
rows from \(\cO(1)\) so that each group has at least two rows,
including at least one such added row in the construction.

We keep a second quotient to fix the boundary of ampleness.
Choose a line \(\ell\subset\Lambda\) disjoint from \(C\), possible
since \(C\cap\Lambda\) is finite. Use the projection onto one
distinguished added copy of \(\cO(1)\) along this line. Set
\[
 \cF'=\ker\big(V\to i_*Q\oplus i_{\ell*}\cO_\ell(1)\big),
\]
where \(i_\ell\) is the line inclusion. The two maps use disjoint
summands of \(V\), so the displayed map is surjective.

Let group \(j\) have \(k_j+1\) rows and sum \(b_j\).
Choose a common large \(D>r\), \(D\equiv1\bmod r\), and integers \(t_{ji}\)
as large as required with
\[
 b_j+r\sum_{i=1}^{k_j}t_{ji}=D .
\]
This is possible by first imposing all lower bounds and then
increasing one entry in each group. We take the columns of a map
\begin{equation}\label{eq:columns}
 \bigoplus_{j,i}\cO(-t_{ji})\lra V
\end{equation}
from \(H^0(\cF'(t_{ji}))\), with \(\cF'(t_{ji})\) generated.
Off \(\ell\) the same incidence argument applies with \(r'=r\).
On \(\ell\) the image has dimension \(\rk V-3\). The codimension
of dependence of \(\rk V-r\) columns there is \(r-2>1\).
Thus general columns are independent everywhere.

There is also a nonempty open set of choices giving quotient
\(\cO_C[D]^{\oplus r}\) on \(C\). To see nonemptiness, in each
group use column \(i\) only in rows \(i,i+1\), with entries
\(P_i,Q_i\) of the row degrees plus \(rt_{ji}\). Take all zeros
of the \(P_i\) in a fixed nonempty finite set containing
\(C\cap\Lambda\), making each \(P_i\) vanish on that intersection.
Take all zeros of the \(Q_i\) at a point outside the set. The
degrees are sufficiently large. The two end minors are the products
of the \(P_i\) and of the \(Q_i\), with no common zero, and the
quotient in each group is a line of degree \(D\).
At \(C\cap\Lambda\) all components in \(V_0\) vanish by the
first-row placement.

These columns lift. Since \(C\) misses \(\ell\), the image sheaf of
\(\cF'\to V|_C\) is
the kernel of evaluation to \(Q|_{C\cap\Lambda}\), by tensoring
the defining sequence with \(\cO_C\) and using the reduced
intersection. Its presentation from \(\cF'\) has a fixed coherent
kernel, so Serre vanishing gives surjectivity on sections after
the chosen large twists. On the open locus of full rank along \(C\)
the prescribed splitting of the quotient is equivalent to vanishing
of its sections after twisting by \(\cO_C[-D-1]\), since the total
degree is \(rD\). This is open by semicontinuity. The parameter
space is irreducible, so both open conditions hold simultaneously.

The quotient \(E\) is ample, retains \(Q\) on the plane and
\(\cO_\ell(1)\) on the line, and has \(c_1(E)=D\). The same splitting persists on a general projective
translate of \(C\) by the same vanishing test. Such a translate
meets the nonvanishing locus of any given determinant map.
The slope test proves stability since \(\gcd(D,r)=1\).
The bound on \(\delta_P^+\) follows from \eqref{eq:restrict}
and \eqref{eq:twist}.

Finally, \(V_{n,m}(-1)\) is nef by Lemma~\ref{lem:filtration}
and \(T_{\PP^n}(-1)\) is generated. Thus \(E(-1)\) is nef, by
the two quotient constructions. It has a trivial line quotient
on \(\ell\), excluding ampleness. The distinguished summand gives
a section of \(E(-1)\) mapping to one on \(\ell\). Generation of
\(E(m-n)\) follows by passing generation of \(W_m(m)\) in
Theorem~\ref{thm:sym} through the quotients, since all added
summands are generated after this twist.
\end{proof}

\section{Rank three on threefolds}\label{sec:three}

\subsection{An obstruction to subtracting line bundles}

The codimension \(r-1\) along the plane in the preceding argument
equals two when \(r=3\). In fact there is a Chern class obstruction
for the following choice of the original quotient. Take \(n=3\)
and fix a root \(y_0\) defining \(\Lambda\). Let \(\ell\) be the
line of degree-two divisors containing \(y_0\). Restriction of
\eqref{eq:proj} to \(\PP^1\times\{y_0\}\) gives
\(H|_\ell=\cO(4)\oplus\cO\) since \(H^1(\cO_{\PP^1}(4))=0\).
Choose coordinates making \(\ell\) a coordinate line and let
\(h_m\) be the coordinate power map. Put \(d=4m\).

The inverse image \(a^{-1}\Lambda\) is the Cartier sum of
\(\PP^2\times\{y_0\}\) and \(\ell\times\PP^1\), since evaluation
of the product at \(y_0\) factors. The kernel of restriction to
the first component is the sheaf on the second with a twist by
\(-1\) on its second factor. The map from the latter component to
\(\Lambda\) is \(\pi\). By finite base change the kernel \(K\) in
\eqref{eq:planequot} is
\[
 K\simeq\pi_*\cO(d+3,2)\oplus\pi_*\cO(3,2).
\]
The two-root case of \eqref{eq:filtration} gives Chern numbers
\(a+b-1\) and \((a(a-1)+b(b-1))/2\) for \(\pi_*\cO(a,b)\).
Thus
\[
 c_1(K)=d+8,\qquad c_2(K)=(d^2+13d+48)/2 .
\]
If three lines \(\cO(-t_i)\), \(t_i\ge0\), formed a direct-sum
subbundle, the quotient line would have second Chern number
\(c_2(K)+c_1(K)\sum_i t_i+\sum_{i\le j}t_it_j>0\), impossible.
This excludes that particular reduction preserving the quotient.
Instead we first include \(H\) as a subbundle, extend to
three-space, and recover a quotient on the plane.

\subsection{An extension class with specified multiplication maps}

Let \(T_j=H^0(\PP^2,\cO(j))\).

\begin{lemma}\label{lem:extension}
There is a class \(e\in H^1(H(-4))\) for which
\[
 \copyeq{mu_e: T_3 -> H^1(H(-1)), f |-> fe}{
 \mu_e:T_3\lra H^1(H(-1)),\qquad f\mapsto fe}
\]
is surjective. Its kernel \(K_e\) has dimension four, and the
multiplication maps satisfy
\begin{equation}\label{eq:two}
 \copyeq{T_1 tensor K_e -> T_4 is injective, T_2 tensor K_e -> T_5 is surjective}{
 T_1\otimes K_e\lra T_4\ \text{ is injective},\qquad
 T_2\otimes K_e\lra T_5\ \text{ is surjective}.}
\end{equation}
In particular the cubics in \(K_e\) have no common zero on the plane.
\end{lemma}

\begin{proof}
By \eqref{eq:planeh} the target of \(\mu_e\) has dimension six.
This gives an upper bound on the rank in characteristic zero
before any reduction. We will exhibit six independent necessary
equations for membership in the kernel. The last two tests in
\eqref{eq:two} will control the presentation of the extension
and its elementary transformation, respectively.

\smallskip
\noindent\emph{A cocycle.}
Use the original complex matrices in Section~\ref{sec:plane}.
In homogeneous coordinates \(x=(x_0,x_1)\), \(y=(y_0,y_1)\)
write
\[
 F(x,y)=\prod_{M\in\cM}\det(Mx,y),\qquad
 (X_0,X_1,X_2)=(x_0y_0,x_0y_1+x_1y_0,x_1y_1).
\]
Here \(F\) defines \(D\) and the \(X_i\) are coordinates on the
plane. In \eqref{eq:proj}, \(K_1(-4,-4)=\cO(0,-8)\).
On the two standard opens of the second factor take the
\v Cech cocycle
\[
 w(y)=\sum_{l=1}^7 w_l y_0^{l-8}y_1^{-l},
 \qquad (w_1,\ldots,w_7)=(7,3,2,8,9,4,1).
\]
Map it to \((Fw,0)\) in \(G(-4,-4)\) and add its image by
interchange, using the common refinement of the covers.
The resulting invariant class defines \(e\), since finite
pushforward and averaging identify the invariant cohomology
with that of \(H(-4)\).

\smallskip
\noindent\emph{Necessary equations.}
For \(f\in T_3\) write
\(F(x,y)f(X)=\sum_{j=0}^7 a_j(x)y_0^{7-j}y_1^j\), and set
\begin{equation}\label{eq:laurent}
 \copyeq{P_f(x,y) = sum_(l=1)^7 w_l sum_(j=l)^7 a_j(x) y_0^(l-j-1) y_1^(j-l)}{
 P_f(x,y)=\sum_{l=1}^7 w_l\sum_{j=l}^7
                    a_j(x)y_0^{l-j-1}y_1^{j-l}.}
\end{equation}
These are exactly the terms of \(Ffw\) regular on \(\copyeq{y_0 != 0}{y_0\ne0}\).
The rest are regular on \(\copyeq{y_1 != 0}{y_1\ne0}\). Using the first part and
the negative of the rest as primitives (with difference taken in
that order), and doing the same with
the factors interchanged, gives on \(\copyeq{x_0 y_0 != 0}{x_0y_0\ne0}\) the primitive
\((P_f(x,y),P_f(y,x))\) in
\(\cO(7,-1)\oplus\cO(-1,7)\).
This direct sum has no global sections. If \(fe=0\), a primitive
in \(G(-1,-1)\) therefore agrees with the displayed one in the
ambient direct sum, by uniqueness. The gluing at \(y=Mx\) uses
exactly the representatives \(x,Mx\), so
\begin{equation}\label{eq:test}
 \copyeq{P_f(x,Mx)-P_f(Mx,x) = 0 for M = C, CA, CB}{P_f(x,Mx)-P_f(Mx,x)=0,\qquad M=C,CA,CB}
\end{equation}
where both first coordinates are nonzero. We only use necessity.

\smallskip
\noindent\emph{Removing the apparent poles.}
There is a polynomial form of the test. For \(\copyeq{M != Id}{M\ne\id}\), put
\(Y=(1,T)\) and define the binary sextic
\begin{equation}\label{eq:sextic}
 \copyeq{S_(M,f)(x) = sum_(l=1)^7 w_l [T^(l-1)] ( f(x_0,x_0 T+x_1,x_1 T) prod_(N in Mset, N != M) det(Nx,Y) )}{
 S_{M,f}(x)=\sum_{l=1}^7 w_l[T^{l-1}]
 \left(f(x_0,x_0T+x_1,x_1T)
   \prod_{\substack{N\in\cM\\N\ne M}}\det(Nx,Y)\right).}
\end{equation}
Here \([T^j]\) denotes coefficient extraction. To see why one
factor disappears, write \(y=Mx\) and denote the polynomial inside
the parentheses by \(\sum_{k=0}^6 b_kT^k\). In the product with
\(y_0T-y_1\) we have \(a_j=y_0b_{j-1}-y_1b_j\), with \(b_7=0\).
Consequently
\[
 \copyeq{sum_(j=l)^7 a_j y_0^(l-j-1) y_1^(j-l) = b_(l-1)}{
 \sum_{j=l}^7 a_j y_0^{l-j-1}y_1^{j-l}=b_{l-1}}
\]
by telescoping. Thus \(P_f(x,Mx)=S_{M,f}(x)\). Since \(M^2=\id\),
the left side of \eqref{eq:test} is the polynomial
\[
 \copyeq{S_(M,f)(x) - S_(M,f)(Mx)}{S_{M,f}(x)-S_{M,f}(Mx).}
\]
This identity first holds on the indicated chart and then extends
the condition to every \(x\). In particular seven distinct
projective arguments suffice to test one entire graph.

\smallskip
\noindent\emph{Three nonzero minors.}
Set \(r_2=\sqrt2\), \(d_2=\sqrt{2+2\sqrt2}\).
For integral monomials \(f\), the coefficients of the sextic
test belong to \(\Z[1/2,r_2,i]\). In \eqref{eq:sextic} the two remaining
nonidentity matrices contribute a factor \(d_2^{-2}\).
Substitution of \(Mx\) contributes a further factor \(d_2^{-6}\)
by homogeneity, and \(d_2^{-2}=(r_2-1)/2\). The reduction
\[
 \copyeq{(r_2,i) |-> (51,15) in F_113}{
 (r_2,i)\longmapsto(51,15)\quad\text{in }\mathbb F_{113}}
\]
is well defined since \(1,r_2,i,r_2i\) are independent over
\(\mathbb Q\), \(51^2\equiv2\) and \(15^2\equiv-1\) modulo \(113\).
For evaluations in the original coordinates one may take
\(\copyeq{d_2 |-> 45}{d_2\mapsto45}\) since \(45^2\equiv2+2\cdot51\).

Form a matrix \(M_3\) of \eqref{eq:test} on the ten monomials of
degree three in \(X_0,X_1,X_2\), with exponent triples in increasing
lexicographic order. Use six rows, each at \(x=(1,u)\):
\[
 \copyeq{(M,u) = (C,1),(C,2),(C,3),(CA,1),(CA,2),(CB,0)}{
 (M,u)=(C,1),(C,2),(C,3),(CA,1),(CA,2),(CB,0).}
\]
In these rows \(\copyeq{(Mx)_0 != 0}{(Mx)_0\ne0}\) after reduction, so either expression
for the test can be used. The first six columns have determinant
\(47\bmod 113\). Reducing these six
rows to \((I_6\mid D_0)\) gives
\begin{equation}\label{eq:block}
 \copyeq{D_0 = [[112,48,32,56],[105,60,49,75],[23,32,107,89],[89,103,22,40],[111,112,44,33],[45,89,96,71]] mod 113}{
 D_0=\begin{pmatrix}
112&48&32&56\\
105&60&49&75\\
23&32&107&89\\
89&103&22&40\\
111&112&44&33\\
45&89&96&71
 \end{pmatrix}\pmod {113}.}
\end{equation}
For example, the first column \(f=X_2^3\) contributes \(x_1^3T^3\)
in \eqref{eq:sextic}. At \(x=(1,1)\), the first entry is
\[
 \copyeq{S_(C,f)(x) - S_(C,f)(Cx) = 134+94 sqrt(2) - i(88+70 sqrt(2)) = 4 mod 113}{
 S_{C,f}(x)-S_{C,f}(Cx)=134+94\sqrt2-i(88+70\sqrt2)
       \equiv4\pmod {113}.}
\]
Both terms use the given homogeneous coordinates, with no
intermediate projective rescaling.

Necessity gives \(\ker\mu_e\subseteq\ker M_3\) over \(\C\).
The minor gives rank at least six there. Since \(\mu_e\) has rank
at most six, the kernels coincide and \(\mu_e\) is surjective.
Solve using the same six rows in characteristic zero, with the last
four coordinates free. The four resulting kernel vectors reduce to
the columns of \(\binom{-D_0}{I_4}\).

For \(b=1,2\), let \(A_b\) have as columns the products of these
four cubics with the monomials of degree \(b\). Use the cubic as
outer index and the multiplier as inner index. Both the multiplier
list and the output rows are in increasing lexicographic order
of exponent triples, starting at zero. For a multiplier with
exponent \(\kappa\), the entry at \(\nu\) is the cubic entry at
\(\nu-\kappa\), or zero for a negative coordinate.
We obtain the following minors.
\[
\copyeq{mod 113: A_1 (15x12), rows 0..11, all columns, determinant 26. A_2 (21x24), all rows, columns 0..19 and 23, determinant 46}{
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c}
 &\text{size of matrix}&\text{rows}&\text{columns}&\det\bmod113\\
 \hline
 A_1&15\times12&0,\ldots,11&\text{all}&26\\
 A_2&21\times24&\text{all}&0,\ldots,19,23&46
\end{array}}
\]
Thus \(A_1\) has full column rank and \(A_2\) has full row rank
in characteristic zero. Indeed the only new denominator in solving
for the cubics is a unit at the chosen prime. A common zero of
the cubics would be a zero of every quintic, which is impossible.
\end{proof}

\subsection{Extension and elementary transformation}

\begin{proposition}\label{prop:three}
For each integer \(m\ge1\) there is a stable nef bundle \(N_m\)
of rank three on \(\PP^3\), with \(N_m(m)\) globally generated and
\begin{equation}\label{eq:rankthree}
 \copyeq{c_1(N_m) = 8m-1, delta_P^+(N_m) >= m delta}{
 c_1(N_m)=8m-1,\qquad \delta_P^+(N_m)\ge m\delta.}
\end{equation}
It is not ample. For \(m\ge16\) its first twist is stable and ample,
has first degree \(8m+2\), and admits no smooth strongly
pseudoconvex Finsler metric with semipositive Kobayashi curvature.
\end{proposition}

\begin{proof}
Use the extension \(0\to H\to J\to\cO(4)\to0\) corresponding to
\(e\) in Lemma~\ref{lem:extension}. The long exact sequences give
\[
 H^0(J(-1))=\ker\mu_e,\qquad H^1(J(-1))=H^2(J(-2))=0,
 \qquad H^0(J)\simeq T_4 .
\]
Thus \(J\) is globally generated by the generation criterion in
Section~\ref{sec:pullback}. A basis of four sections of
\(J(-1)\) gives twelve independent linear multiples by the lemma.
Complete these by three sections of \(J\). We get a surjection
\(\cO(1)^4\oplus\cO^3\to J\) inducing an isomorphism on sections.
Its kernel \(U\) has \(H^1(U)=H^2(U(-1))=0\) by the same sequences.
Thus \(U(1)\) is generated, of rank four with trivial determinant.
Four sections forming a basis at one point have determinant a
nonzero constant, giving \(U=\cO(-1)^4\).

Place this plane as a coordinate plane \(\Lambda\) in \(\PP^3\).
Lift the matrix presenting \(J\) to obtain
\begin{equation}\label{eq:resolution}
 0\lra\cO(-1)^4\lra\cO(1)^4\oplus\cO^3\lra J_3\lra0 .
\end{equation}
Indeed all entries have degree one or two, so their values can be
prescribed freely at each fixed point off the plane without changing
the restriction. The locus of rank drop in \(7\times4\) matrices
has codimension four. General lifts are therefore everywhere of
full rank. In particular \(J_3\) is generated and \(c_1(J_3)=8\).

Write \(\psi_m\) for coordinate powering on \(\PP^3\),
\(h_m=\psi_m|_\Lambda\), \(V=\psi_m^*J_3\) and
\(\copyeq{i: Lambda into P^3}{i:\Lambda\hookrightarrow\PP^3}\).
Use the elementary transformation
\[
 N_m=\ker(V\lra i_*\cO_\Lambda(4m)).
\]
In a local basis one entry must be divisible by the plane
equation. Thus \(N_m\) is locally free of first degree \(8m-1\).
Its restriction to the plane and its image there give two sequences:
\begin{gather}
 \copyeq{0 -> O_Lambda(4m-1) -> N_m restricted to Lambda -> h_m^* H -> 0}{
 0\lra\cO_\Lambda(4m-1)\lra N_m|_\Lambda
       \lra h_m^*H\lra0,}\label{eq:transform}\\
 \copyeq{0 -> V(-1) -> N_m -> i_*(h_m^* H) -> 0}{
 0\lra V(-1)\lra N_m\lra i_*h_m^*H\lra0.}\label{eq:transformtwo}
\end{gather}
The kernel in \eqref{eq:transform} includes the conormal factor.
The quotient \(h_m^*H\) is nef
and not ample, since \(h_m\) is finite. It gives the threshold
bound by Proposition~\ref{prop:index} and precludes ampleness of
\(N_m\).

\smallskip
\noindent\emph{Nefness before twisting.}
On curves contained in the plane use \eqref{eq:transform}.
Off the plane we must also control quotient lines on curves that
meet it. In the pullback of \eqref{eq:resolution} put
\(T=\cO(m)^4\), and let \(T'\) be the kernel of
\[
 T\lra V\lra i_*\cO_\Lambda(4m).
\]
This composite is surjective as a map of sheaves. Indeed its
entries on the plane are the pullbacks of the four cubics in
Lemma~\ref{lem:extension}, which have no common zero.
Consequently
\begin{equation}\label{eq:quotientT}
 \copyeq{N_m / im(T' -> N_m) is isomorphic to V / im(T -> V), a quotient of O^3}{
 N_m/\operatorname{im}(T'\to N_m)
       \simeq V/\operatorname{im}(T\to V)
       \quad\text{is a quotient of }\cO^3.}
\end{equation}
For the isomorphism, subtract a local lift from \(T\) to land in
\(N_m\). The ambiguity is exactly the image of \(T'\).

Pull back to a smooth projective curve not mapped into the plane.
A negative-degree quotient line of the pullback of \(N_m\) would
annihilate \(T(-1)=\cO(m-1)^4\), which maps into \(T'\).
It would therefore annihilate \(T'\) generically and hence everywhere,
since the target is a line bundle. By right exactness and
\eqref{eq:quotientT} it would be generated, a contradiction.
This argument allows arbitrary intersection multiplicities with
the plane.

Twist \eqref{eq:transformtwo} by \(m\). The left term is generated
and its first cohomology vanishes, by the pulled-back resolution
and the vanishing of intermediate cohomology of lines on \(\PP^3\).
The right term is generated because \(h_m^*H(m)=h_m^*(H(1))\).
Its sections lift, proving generation of \(N_m(m)\).

\smallskip
\noindent\emph{Stability.}
A rank-one subsheaf of \(N_m\) with determinant \(\cO(b)\)
gives a nonzero map \(\cO(b)\to V\). The pulled-back resolution
gives \(b\le m\). In rank two there is a nonzero map
\(\cO(b)\to\bigwedge^2 V=V^\vee(8m)\).
For \(t<4m\) the sequence
\[
 0\lra\cO_\Lambda(t-4m)\lra V^\vee(t)|_\Lambda
 \lra (h_m^*H)(t-4m)\lra0
\]
has no sections at either end, by \(H^\vee=H(-4)\) and
\(\delta_P(h_m^*H)=m\delta>0\). Any section upstairs would then
be divisible by the plane equation repeatedly, so
\(H^0(V^\vee(t))=0\). Thus \(b\le4m\) in rank two. The two
slope bounds \(m,2m\) are strictly below \((8m-1)/3\), even at
\(m=1\). Finally \(N_m(1)\) is ample and its norm threshold is at
least \(m\delta-1\), positive from \(m=16\) on.
\end{proof}

\section{Normalized curvature bounds}\label{sec:conclusion}

\subsection{Proof of the main theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In each case we have a stable nef bundle \(N\) on \(\PP^n\) which
is not ample and satisfies
\begin{equation}\label{eq:model}
 \copyeq{det N = P^c, N(h) globally generated, delta_P^+(N) >= lambda > 1/16}{
 \det N=P^c,\quad N(h)\text{ globally generated},\quad
 \delta_P^+(N)\ge\lambda>1/16.}
\end{equation}
Here \(P=\cO(1)\). The following choices specify all constants.
In the second row fix a sufficiently large \(m\) as in
Proposition~\ref{prop:allplane}. In the last row take \(m=16n\)
and use the integer \(D\) in Proposition~\ref{prop:alllarge}.
\[
\copyeq{(n,r): N, c, h, lambda. (2,2): H, 4, 1, delta. (2,r>=3): E(-1), 4m+2+sum_(i=3)^r a_i-r, m, m delta. (3,3): N_1, 7, 1, delta. n>=3 and r>=max(n,4): E(-1), D-r, m-n+1, m delta-n+1}{
\begin{array}{l@{\qquad}l@{\qquad}c@{\qquad}c@{\qquad}c}
 (n,r)&N&c&h&\lambda\\
 \hline
 (2,2)&H&4&1&\delta\\
 (2,r),\ r\ge3&E(-1)&4m+2+\sum_{i=3}^r a_i-r&m&m\delta\\
 (3,3)&N_1&7&1&\delta\\
 n\ge3,\ r\ge\max(n,4)&E(-1)&D-r&m-n+1&m\delta-n+1
\end{array}}
\]
The first and third rows follow from Theorem~\ref{thm:delta},
\eqref{eq:planeh} and Proposition~\ref{prop:three}. For the other
rows apply the twist rule to the propositions just cited.
In particular \(h\) controls an actual generating twist.
It need not be minimal.

With \(g^*P=A^a\) as in Section~\ref{sec:pullback}, set
\(f_d=\psi_d\circ g\), where \(\psi_d\) is coordinate powering
of degree \(d\) in the homogeneous coordinates. Put
\(B_{d,0}=f_d^*N\). It is stable by Lemma~\ref{lem:stable}, and
is nef and not ample by finite pullback and descent. The
determinant of \(B_{d,j}\) follows from \(f_d^*P=A^{ad}\).
On the projectivized dual the rational twist by \(t\) times this
determinant adds \(j+(acd+rj)t\) times the polarizing class to
the tautological class of \(B_{d,0}\). Exactly the positive
additions are ample. Indeed every positive addition suffices by
nefness and relative ampleness. A nonpositive addition cannot
suffice since adding a nef class to an ample class preserves
ampleness. This gives \eqref{eq:ampleboundary}.

Proposition~\ref{prop:index} and Lemma~\ref{lem:polar} give
\[
 \copyeq{b_F(B_(d,j),omega) >= delta_A^+(B_(d,j)) = ad delta_P^+(N) - j >= ad lambda - j}{
 \bF(B_{d,j},\omega)\ge\delta_A^+(B_{d,j})
       =ad\,\delta_P^+(N)-j\ge ad\lambda-j.}
\]
For the reverse bound, \(B_{d,ad h}=f_d^*(N(h))\) is generated.
Use a quotient metric there and tensor by \(A^{j-ad h}\)
with the given metric on \(A\). The curvature is bounded below by
\((j-ad h)\omega\). This proves \eqref{eq:family} without comparing
a degenerate pullback form with \(\omega\) at the branch locus.
\end{proof}

\subsection{Twists by the determinant}

For a bundle \(B\) with ample determinant, the ample threshold
\(\sA(B)\) is the infimum of rational \(t\) for which
\(B\otimes(\det B)^t\) is ample as a rational twist. Equivalently,
test the tautological class plus \(t\) times the pullback of
\(c_1(\det B)\). The Griffiths threshold \(\sG(B)\) is the infimum of
real \(t\) for which some smooth Hermitian metric \(h\) makes
\(\Theta_h+t(\tr\Theta_h)\id\) Griffiths positive
\cite[(1.7) and Definition~1.8]{Demailly}. We use the same curvature
normalization for both terms.

\begin{proposition}\label{prop:dem}
If \(\copyeq{det B = A^(tensor k)}{\det B=A^{\otimes k}}\)
with \(k>0\) and \(\copyeq{b_H(B,omega) > 0}{\bH(B,\omega)>0}\),
then
\begin{equation}\label{eq:dembound}
 \copyeq{tau_G(B) = b_H(B,omega)/k}{\sG(B)=\bH(B,\omega)/k.}
\end{equation}
In particular, with the choices of Theorem~\ref{thm:main},
\begin{equation}\label{eq:boundary}
 \copyeq{tau_A(B_(d,1)) -> 0 from below, liminf_(d -> infinity) tau_G(B_(d,1)) >= lambda/c}{
 \sA(B_{d,1})\longrightarrow0^-,\qquad
 \liminf_{d\to\infty}\sG(B_{d,1})\ge\frac{\lambda}{c}.}
\end{equation}
For the surface family in Corollary~\ref{cor:surface} and \(m\ge16\),
\begin{equation}\label{eq:limits}
 \copyeq{tau_A(E_m) = -1/(4m+2), (m delta - 1)/(4m+2) <= tau_G(E_m) <= (m-1)/(4m+2)}{
 \sA(E_m)=-\frac1{4m+2},\qquad
 \frac{m\delta-1}{4m+2}\le\sG(E_m)\le\frac{m-1}{4m+2}.}
\end{equation}
\end{proposition}

\begin{proof}
For a metric witnessing Griffiths positivity of the modified tensor,
taking its trace and integrating against \(\omega^{n-1}\) gives
\(1+rt>0\), where \(r=\rk B\). Fix \(h_A\) of curvature \(\omega\)
and write \(\det h=h_A^k e^{-\phi}\). Then \(h'=e^{-t\phi}h\)
satisfies
\[
 \Theta_{h'}+tk\omega\,\id=\Theta_h+t(\tr\Theta_h)\id .
\]
This change is reversible for \(1+rt>0\), because the determinant
potential of \(h'\) is \((1+rt)\phi\). Under the hypothesis on
\(\bH\) no \(t\le0\) is admissible. For positive \(t\) the strict
and non-strict lower curvature tests have the same infimum, since
one may increase \(t\) by an arbitrarily small positive number.
This proves \eqref{eq:dembound}. For \(j=1\), once \(ad\ge16\),
the lower bound in \eqref{eq:family} is positive. Dividing by
\(acd+r\) and taking the lower limit proves the Griffiths bound
in \eqref{eq:boundary}. The ample threshold follows from
\eqref{eq:ampleboundary}.

For \eqref{eq:limits} use \(L\) for the polarization and
\eqref{eq:surfacebound}. The bundle \(E_m\otimes L^{-1}=f^*H\)
is nef and not ample, so the same computation of the ample
threshold applies.
\end{proof}

\noindent
In particular the lower limit in \eqref{eq:boundary} is at least
\(\delta/4>1/64\) in dimension and rank two, and at least
\(\delta/7>1/112\) in dimension and rank three. On the plane
the same bound \(\liminf_{m\to\infty}\sG(E)\ge\delta/4\)
holds in each fixed
rank \(r\ge3\) as the parameter \(m\) of
Proposition~\ref{prop:allplane} increases. Indeed
\(c_1(E)=4m+O_r(1)\), \(E(-1)\) is nef and not ample, and
\(\delta_P^+(E)\ge m\delta-1\).

\subsection{Separating the two thresholds}

The distinction in Proposition~\ref{prop:index} between a nonzero
seminorm and a norm persists even at a fixed rank and determinant.

\begin{corollary}\label{cor:separation}
For \(n\ge2\) and \(r\ge\max(3,n)\) there are stable ample
families \(B_d\) satisfying \eqref{eq:main} with constants
depending only on \(n,r\) such that, for some
\(\copyeq{eta_(n,r) > 0}{\eta_{n,r}>0}\) depending only on \(n,r\),
\begin{equation}\label{eq:separation}
 \copyeq{delta_A(B_d) <= -eta_(n,r) u_d < 0 < eta_(n,r) u_d <= delta_A^+(B_d)}{
 \delta_A(B_d)\le-\eta_{n,r}u_d<0<\eta_{n,r}u_d\le\delta_A^+(B_d).}
\end{equation}
For \(n\ge3\) and \(r=n(n-1)\) there is simultaneously a second
family \(C_d\) of stable ample bundles satisfying \eqref{eq:main} with
\(\copyeq{det(C_d) is isomorphic to det(B_d)}{\det C_d\simeq\det B_d}\)
and \(\copyeq{delta_A(C_d) >= eta_(n,r) u_d}{\delta_A(C_d)\ge\eta_{n,r}u_d}\).
Thus a nonzero plurisubharmonic seminorm exists on \(B_d^\vee\)
and none exists on \(C_d^\vee\).
\end{corollary}

\begin{proof}
In the last three rows of the table in the proof of
Theorem~\ref{thm:main}, the model \(N\) has a nonzero section.
For the plane this follows from the subline \(\cO(a_r-1)\) of
\(E(-1)\). For \(n=r=3\), use \(V(-1)\subset N_1\) in
\eqref{eq:transformtwo} and the four sections given by
\eqref{eq:resolution}. In the remaining cases use the section
detected on \(\ell\) in Proposition~\ref{prop:alllarge}.

Consequently \(\delta_P(N)\le0\) by absolute evaluation. For
\(B_d=B_{32d,ad}\) we obtain
\(\delta_A(B_d)\le-ad\) and
\(\delta_A^+(B_d)\ge ad(32\lambda-1)>ad\).
This gives \eqref{eq:separation} with \(\eta_{n,r}=r/(32c+r)\).

For the final assertion, in rank \(n(n-1)\) take also
\(E'=V_{n,m}\) with \(m\) satisfying both bounds in
Theorem~\ref{thm:stablepairs}. Then
\(\delta_P(E')\ge m\delta-n>0\). Write \(\det E'=P^{c'}\).
Use
\[
 \copyeq{B_d = B_(32c'd,ac'd), C_d = f_((32c+r)d)^* E'}{
 B_d=B_{32c'd,ac'd},\qquad C_d=f_{(32c+r)d}^*E'.}
\]
Both determinants are \(A^{a(32c+r)c'd}\). The first comparison
is unchanged, and \(\delta_A(C_d)=a(32c+r)d\,\delta_P(E')\).
Decrease \(\eta_{n,r}\) to at most \(r\delta_P(E')/c'\).
The curvature bounds for \(C_d\) follow from this inequality and
generation of \(E'(m-n)\) by Theorem~\ref{thm:sym}. Use the smaller
lower constant and the larger upper constant for the two families.
\end{proof}

\section{Convexity of the projective complement}\label{sec:convexity}

For \(E\) of rank \(r\) on \(X\) of dimension \(n\), set
\[
 U_E=\PP(\cO_X\oplus E)\sm\PP(\cO_X).
\]
The omitted zero section has normal bundle \(E\).
Let \(q_{\min}(U_E)\) be the least \(q\) for which there exists
a smooth proper exhaustion bounded below with at least \(n+r-q+1\) positive Levi
eigenvalues outside a compact set.

\begin{corollary}\label{cor:q}
For \(\copyeq{E = B_(d,j)}{E=B_{d,j}}\)
in Theorem~\ref{thm:main} with
\(1\le j\le ad/16\), one has
\begin{equation}\label{eq:q}
 \copyeq{r+1 <= q_min(U_E) <= r+n-1}{r+1\le q_{\min}(U_E)\le r+n-1.}
\end{equation}
In particular the value is \(r+1\) on surfaces.
\end{corollary}

\begin{proof}
We give the support-function argument of
\cite[Lemma~5.2 and Corollary~5.3]{LiuWan} in the form needed for
our threshold. Suppose there is an \(r\)-convex exhaustion. Above
a sufficiently high regular value, adjoin the zero section to the
superlevel set. This gives a relatively compact neighbourhood
\(\Omega\) in the affine chart \(E\), since the projective completion
is compact and the exhaustion is proper. Near its boundary take as
outward defining function \(f\) the regular value minus the
exhaustion. Its Levi form on the complex boundary tangent space has
at least \(n\) negative eigenvalues. Put
\[
 N(x,\xi)=\max_{v\in E_x\cap\overline\Omega}|\xi(v)|.
\]
This is an upper semicontinuous fibre norm. For nonzero \(\xi\)
take a maximizing boundary point \(v\) and choose a phase so that
\(\ell=\Re(e^{i\theta}\xi)\) is maximized there with value \(N(x,\xi)\).

The vertical differential of \(f\) is nonzero there. Otherwise the
whole vertical space would be complex tangent, meeting a negative
complex \(n\)-plane nontrivially in the tangent space of dimension
\(n+r-1\). Some real vertical direction would have negative second
derivative of \(f\). Perturbing that direction and choosing a sign
makes \(\ell\) increase into the interior, a contradiction.
Now \(d\ell\) on the fibre is a positive multiple of the vertical
differential of \(f\). The real Hessian of \(f\) is nonnegative on
real vertical tangents to the boundary, by differentiating along
boundary curves at the maximum of \(\ell\).

Thus the negative complex \(n\)-plane projects isomorphically onto
the base tangent space. Choose a local holomorphic section through
\(v\) with this tangent plane. The linear term of \(f\) on it
vanishes. The pure holomorphic quadratic term and its conjugate
can be cancelled by choosing the section's quadratic jet, since
the vertical differential is nonzero. The remaining quadratic term
is negative definite. This section lies in \(\Omega\) off the
contact point near the centre. The absolute pairing with the dual
variable touches \(N\) from below and gives the submean inequality
on every disc, including discs tangent to a fibre. At zero the
inequality is automatic. This gives a plurisubharmonic norm in
contradiction with \(\delta_A^+(E)>0\).

For the other bound, as in \cite[Proposition~5.4]{LiuWan}, stability
and positive degree give a Hermitian--Einstein metric \(h\) with
positive scalar mean curvature by the Uhlenbeck--Yau theorem \cite{UY,UYnote}. In a Chern normal
frame the Levi form of \(1/h(v,v)\) has positive horizontal trace,
a positive vertical radial direction, and zero mixed terms at the
point. Indeed the horizontal block is the contracted curvature in
the direction \(v\) divided by \(h(v,v)^2\), and radial restriction
is a positive multiple of \(|z|^{-2}\) near \(z=1\). There are at
least two positive directions. Cutting this function off smoothly
away from the zero section gives the asserted exhaustion.
\end{proof}

By \cite[Proposition~5.1]{LiuWan} there is also, for each of these
bundles, a connected smooth Stein hypersurface in the complement
of its zero section in \(E\), locally closed in the analytic
topology, on which every smooth strongly pseudoconvex squared
Finsler metric has a nondegenerate critical point with at least
\(r\) positive Levi eigenvalues. The hypersurface can be fixed
before the metric is chosen. Here \(X\) is connected, smooth and projective, \(r\ge2\),
and \eqref{eq:family} gives the required curvature obstruction.

\section{When the gluing admits semipositive curvature}\label{sec:converse}

The graph construction has a converse which does not require a
group action. Let \(C\) be a smooth connected projective curve,
\(L\) a line bundle of positive degree, and \(D\subset C\times C\)
a reduced effective Cartier divisor containing the diagonal, finite
over both factors. Write \(L_i=p_i^*L\). Suppose
\(\alpha:L_1^{-1}|_D\to L_2^{-1}|_D\) is an isomorphism equal to
the identity on the diagonal. Define \(G\) by \eqref{eq:glue} with
\(\beta=(\alpha^\vee)^{-1}\). The local basis used there still
works, without a nodal hypothesis. Its sections identify with
\[
 W_0=\{s\in H^0(C,L):s(y)(\alpha v)=s(x)(v)
       \text{ for }(x,y)\in D,\ v\in L_x^{-1}\}.
\]
Indeed sections of each \(L_i\) come from its own factor, the
diagonal identifies them, and reducedness suffices to test equality
pointwise on \(D\).

\begin{theorem}\label{thm:converse}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(G\) admits a smooth Griffiths-semipositive Hermitian metric.
\item \(G\) is globally generated.
\item There exist a finite surjection \(p:C\to Y\) onto a smooth
connected projective curve and a very ample line bundle \(M\) on
\(Y\) such that
\begin{equation}\label{eq:correspondence}
 \copyeq{L is isomorphic to p^* M and D = C times_Y C}{
 L\simeq p^*M,\qquad D=C\times_Y C,}
\end{equation}
and \(\alpha\) is the identification induced by the pullback.
\end{enumerate}
A nonzero finite plurisubharmonic function on \(G^\vee\) that is a
positive semidefinite Hermitian quadratic form on each fibre exists
if and only if \(\copyeq{W_0 != 0}{W_0\ne0}\).
\end{theorem}

\begin{proof}
\emph{The mixed coefficient.}
Let \(Q\) be such a fibrewise quadratic function, allowing zero,
and \(h\) its Hermitian form, linear in the first entry. Write
\(j_i=\rho_i^\vee\) as before. By compactness \(Q(j_1v)\) is
independent of \(y\) and \(Q(j_2w)\) is independent of \(x\).
For
\[
 K(x,v;y,w)=h(j_1v,j_2w)
\]
fix \(y,w\) and take \(v=v(x)\) holomorphic locally. For every
local holomorphic \(a\) and real \(\eps\) the function
\[
 Q(j_2w+\eps a j_1v)=Q(j_2w)+
       2\eps\Re(aK)+\eps^2|a|^2Q(j_1v)
\]
is subharmonic in \(x\). The first term is constant. Dividing the submean inequality by \(|\eps|\)
after cancelling the constant, and using both signs as \(\eps\to0\),
gives the mean value property for \(\Re(aK)\).
These functions are measurable and locally bounded by polarization
and Cauchy--Schwarz. The mean value property implies harmonicity,
for example by radial smoothing. Thus \(K\) and \(zK\) are complex
harmonic in a local coordinate \(z\), so
\(\partial_{\bar z}K=0\). Reversing the arguments gives
antiholomorphic dependence in the second variable.
Consequently \(K\) belongs to
\(H^0(C,L)\otimes\overline{H^0(C,L)}\). One may recover the
coefficients in the first factor by evaluation at finitely many
points and then use antiholomorphic dependence.

\smallskip
\noindent\emph{Polarization on the correspondence.}
On the diagonal the two inclusions agree, so \(K(x,v;x,v)\) is
real and equals \(Q(j_1v)\). Thus \(K\) is Hermitian symmetric.
Indeed the difference with its adjoint is a holomorphic section on
\(C\times\overline C\) vanishing on the real diagonal. Comparing
the coefficients of \(z^i\bar z^j\) in local frames and continuing
analytically gives zero.

On the normalization of any component of \(D\) write
\((x(t),y(t))\) for the two projections and take a local holomorphic
frame \(v(t)\) over \(x(t)\). From \(j_1v=j_2\alpha v\) one gets
\[
 K(x(t),v(t);y(t),\alpha v(t))
       =K(x(t),v(t);x(t),v(t)).
\]
The same real-diagonal argument makes the first and second
parameters independent. As the first projection is nonconstant,
its local image contains an open set. By continuation and linearity
in the first variable,
\[
 K(z,u;y,\alpha v)=K(z,u;x,v)
       \quad (z\in C,\ u\in L_z^{-1}).
\]
This includes branch points by continuation. Hence the second
factor belongs to \(\overline{W_0}\), and symmetry puts the first
in \(W_0\).

Take a basis \(s_i\) of \(W_0\) and the corresponding sections
\(g_i\) of \(G\). For some constant Hermitian matrix \(B\),
\begin{equation}\label{eq:quadratic}
 Q(\xi)=\sum_{i,j} B_{ij}\,\xi(g_i)
                     \overline{\xi(g_j)} .
\end{equation}
Indeed the matrix of the tensor \(K\) gives the mixed coefficient,
and its diagonal determines both pure coefficients by independence
of the other variable. This proves equality off \(D\), where the
inclusions span. On \(D\), upper semicontinuity gives one inequality
and submean on shrinking balls gives the other, since the right
side is continuous. No positivity of \(B\) on the entire coefficient
space is required.

If \(\copyeq{Q != 0}{Q\ne0}\), then \(\copyeq{W_0 != 0}{W_0\ne0}\). A nonzero section conversely gives
the absolute square of evaluation. For a smooth Griffiths-semipositive
metric, the dual squared norm is plurisubharmonic by
Lemma~\ref{lem:polar} at exponent zero, and is positive definite.
Equation~\eqref{eq:quadratic} then excludes any nonzero covector
annihilating all sections. This proves (i) implies (ii), and a
quotient of a trivial flat bundle gives (i) from (ii).

\smallskip
\noindent\emph{Recovery of the curve and the divisor.}
Assume (ii). The quotient lines show that \(W_0\) generates \(L\).
The resulting map \(\varphi:C\to\PP(W_0^\vee)\) is nonconstant by
positive degree. The inverse image of the diagonal under
\(\varphi\times\varphi\) equals \(D\) as a scheme. Indeed the
two-row evaluation minors generate its ideal. Since the sections
generate \(G\), these minors generate exactly the ideal of \(D\)
by the determinant of the local basis in \eqref{eq:glue}.

Factor \(\varphi=\nu p\) through the normalization \(Y\) of
the image, so \(p:C\to Y\) is finite surjective. The fibre
product \(C\times_Y C\) is a Cartier divisor, generically reduced
by separability and without embedded points, hence reduced.
The two reduced divisors coincide except possibly at finitely
many points over the singularities of the image. Purity implies
they coincide everywhere. In particular \(\nu\) is injective.
If its differential vanished at \(y_0\), take \(x_0\) over \(y_0\)
and a parameter \(u\) at \(y_0\). Near \((x_0,x_0)\) each difference
of affine coordinates would factor as
\[
 \varphi_j(x)-\varphi_j(x')
       =(u(p(x))-u(p(x')))\,b_j(x,x'),\qquad b_j(x_0,x_0)=0 .
\]
These differences cannot generate the principal fibre-product
ideal, a contradiction. Thus \(\nu\) is a proper injective
immersion, hence an embedding. Take \(M=\nu^*\cO(1)\).
Basepoint freedom identifies \(\alpha\) with the induced
identification, pointwise and thus on the reduced divisor.

Conversely under (iii), pull back sections of \(M\). At distinct
image points they separate the two evaluations. At a common image
choose a nonvanishing section and a second whose ratio to the first
is a local coordinate. Their determinant in the ambient sum is
a unit times the local equation of the fibre product. In the basis
of \(G\) the determinant is therefore a unit, also at ramification
points. This gives (ii).
\end{proof}

\begin{example}\label{ex:finite}
For a union of distinct automorphism graphs the list of
automorphisms must itself form a group if (i) holds. Every word
\(g\) in the list and their inverses satisfies \(p(gx)=p(x)\),
so its irreducible graph is one of the components. The fibres of
\(p\) are the orbits, and \(p\) identifies \(Y\) with the smooth
quotient since the induced finite map from the quotient is
generically one-to-one. Conversely the full list suffices with
the canonical identification and a very ample descended line bundle.

For instance on \(\PP^1\) take \(L=\cO(6)\) and just the graphs
of the identity and \(M=\diag(\xi,\xi^{-1})\) for a primitive sixth
root \(\xi\). The sixth powers glue at both intersections.
The projective group has order three and the graph of \(M^2\)
is missing. Thus (i) fails, although a sixth power of a coordinate
gives a nonzero section and hence a nonzero degenerate quadratic
function. The bundle is nef by \eqref{eq:proj}, since the two
kernel degrees on a test curve sum to \(2(v_1+v_2)\), and is
not ample because a ruling has a degree-zero quotient.
\end{example}

\section{Calculation files}\label{sec:files}

Keep the two Python files together and run \texttt{python verify.py}
with Python 3.10 or later. All input data are included. Only
the standard library is required.

The script checks the matrix identities and rational bounds in
Sections~\ref{sec:plane} and \ref{sec:explicit}. For
Lemma~\ref{lem:extension} it computes the Laurent evaluations by
coefficient multiplication and by interpolation on the group of
eighth roots of unity. The latter is exact because the affine
polynomials have degree at most seven. Both orders of the two
arguments are checked at seven points on each graph in
\eqref{eq:test}, including the six rows used in the proof.

The script prints the block \eqref{eq:block} and the three
determinants in the order \(M_3,A_1,A_2\). It uses elimination
and a separate division-free determinant recursion.
The residues are \(47,26,46\) modulo \(113\). For a second reduction
\((r_2,d_2,i)=(31,8,37)\) they are \(32,31,69\) modulo \(137\),
with the same row and column choices. The first prime alone
suffices for the proof.

A separate calculation in \texttt{sextics.py}, invoked by the
same command, works over \(\mathbb Q(\sqrt2,i)\) before reduction.
It uses \eqref{eq:sextic} and evaluates the kernel equations for
each of the four cubics at \((1,u)\), \(0\le u\le6\), on each
of the three graphs. Since the differences are sextics, these
equalities verify their identical vanishing. It also computes the
three nonzero determinants in that field and compares their
reductions at the two primes.

The ordered-root calculation enumerates all \(46\,232\)
orderings for \(2\le n\le8\).
The exchange inequality is tested for all edge sets and
single-pair exchanges for \(2\le n\le6\), a total of
\(1\,743\,852\) exchanges.
The Chern calculation for the kernel on the plane uses
\(1\le m\le250\). The dimension-independent arguments are in
Sections~\ref{sec:sym} and \ref{sec:three}.


\begin{thebibliography}{99}
\raggedright

\bibitem{BDP}
I.~Biswas, S.~Das and A.~J.~Parameswaran,
\emph{Genuinely ramified maps and stable vector bundles},
International Journal of Mathematics \textbf{33} (2022), 2250039.
\href{https://doi.org/10.1142/S0129167X22500392}{doi:10.1142/S0129167X22500392}.
\href{https://arxiv.org/abs/2203.03246v1}{arXiv:2203.03246v1}.

\bibitem{Demailly}
J.-P.~Demailly,
\emph{Monge--Amp\`ere functionals for the curvature tensor of a holomorphic vector bundle},
Analysis Mathematica \textbf{48} (2022), 427--450.
\href{https://doi.org/10.1007/s10476-022-0156-4}{doi:10.1007/s10476-022-0156-4}.

\bibitem{DuXie}
Y.-H.~Du and S.-Y.~Xie,
\emph{Ample vector bundles without Griffiths-semipositive metrics},
\href{https://arxiv.org/abs/2609.26504v1}{arXiv:2609.26504v1} (2026).
\href{https://doi.org/10.48550/arXiv.2609.26504}{doi:10.48550/arXiv.2609.26504}.

\bibitem{GM}
H.~Grauert and G.~M\"ulich,
\emph{Vektorb\"undel vom Rang 2 \"uber dem \(n\)-dimensionalen komplex-projektiven Raum},
Manuscripta Mathematica \textbf{16} (1975), 75--100.
\href{https://doi.org/10.1007/BF01169064}{doi:10.1007/BF01169064}.

\bibitem{Griffiths}
P.~A.~Griffiths,
\emph{Hermitian differential geometry, Chern classes, and positive vector bundles},
in \emph{Global Analysis (Papers in Honor of K. Kodaira)},
University of Tokyo Press, Tokyo, 1969, 185--251.
\href{https://publications.ias.edu/node/185}{Institute for Advanced Study, publication 185}.

\bibitem{Hartshorne}
R.~Hartshorne,
\emph{Ample vector bundles},
Publications Math\'ematiques de l'IH\'ES \textbf{29} (1966), 63--94.
\href{https://doi.org/10.1007/BF02684806}{doi:10.1007/BF02684806}.

\bibitem{Kobayashi}
S.~Kobayashi,
\emph{Negative vector bundles and complex Finsler structures},
Nagoya Mathematical Journal \textbf{57} (1975), 153--166.
\href{https://doi.org/10.1017/S0027763000016615}{doi:10.1017/S0027763000016615}.

\bibitem{LiuWan}
K.~Liu and X.~Wan,
\emph{Stable ample vector bundles without semipositive Kobayashi curvature},
\href{https://arxiv.org/abs/2609.37309v1}{arXiv:2609.37309v1} (2026).
\href{https://doi.org/10.48550/arXiv.2609.37309}{doi:10.48550/arXiv.2609.37309}.

\bibitem{Quadric}
OpenAI,
\emph{Ample rank-two bundles on the quadric surface without Griffiths-positive metrics},
preprint (2026).
\href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/ample-rank-two-bundles-on-the-quadric-surface-without-griffiths-positive-metrics-September-24-2026/paper.pdf}{OpenAI Mathematics, quadric surface paper}.

\bibitem{UY}
K.~Uhlenbeck and S.-T.~Yau,
\emph{On the existence of Hermitian-Yang-Mills connections in stable vector bundles},
Communications on Pure and Applied Mathematics \textbf{39} (1986),
suppl.~1, S257--S293.
\href{https://doi.org/10.1002/cpa.3160390714}{doi:10.1002/cpa.3160390714}.

\bibitem{UYnote}
K.~Uhlenbeck and S.-T.~Yau,
\emph{A note on our previous paper: On the existence of Hermitian Yang--Mills connections in stable vector bundles},
Communications on Pure and Applied Mathematics \textbf{42} (1989), 703--707.
\href{https://doi.org/10.1002/cpa.3160420505}{doi:10.1002/cpa.3160420505}.

\bibitem{Umemura}
H.~Umemura,
\emph{Some results in the theory of vector bundles},
Nagoya Mathematical Journal \textbf{52} (1973), 97--128.
\href{https://doi.org/10.1017/S0027763000015919}{doi:10.1017/S0027763000015919}.

\end{thebibliography}
\end{document}